\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,margin=28mm,top=26mm,bottom=27mm,footskip=12mm]{geometry}
\usepackage{microtype,needspace}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{conjecture}{Conjecture}
\numberwithin{equation}{section}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\calH}{\mathcal H}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\Del}{\widehat{\Delta}}
\newcommand{\Fam}{\widehat{\mathcal M}}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\partitle}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}

\title{Two Conjectures on the Exact Oler Inequality in Three Dimensions and Sharp Oler Inequalities in Higher Dimensions}
\author{Zihan Liu\\Capital Normal University}
\begin{document}
\maketitle
\begin{abstract}
Let $N_d(K)$ be the largest number of unit-separated points in a compact
convex set $K\subset\R^d$. Using the local estimates from our earlier
work \cite{LiuA,LiuB}, we prove that $N_3(K)\le\sqrt2\,V(K)+\frac{1}{\sqrt3}S(K)+c_0V_1(K)+1$
for an absolute constant $c_0$. This bound is uniform even for arbitrarily
thin sets. Our first conjecture specifies the least coefficient of the
first intrinsic volume $V_1$ for which a finite uniform additive constant
exists, and the best constant at that coefficient. Packings in triangular
and pentagonal bipyramids give the respective lower bounds. For $d\ge4$,
we conjecture the bound
\[
 N_d(K)\le \rho_d V_d(K)+\rho_{d-1}V_{d-1}(K)
              +C_d\sum_{j=0}^{d-2} V_j(K),
\]
where $\rho_j$ is the optimal number density of unit-separated points
in $\R^j$ and $C_d$ depends only on $d$. We establish this bound for sets of sufficiently small width and the corresponding inequality for lattice packings. Appendix~B.3 also answers Henk's 2004 question affirmatively by
retaining both leading coefficients in Wills' conjecture \cite{Henk2004}.
\end{abstract}

\medskip
\noindent\textit{Note.}
Appendices~A and~B (pp.~18--28) provide further evidence for
the two conjectures through several special cases.
In Appendix~B.3, we also use the method developed in Appendix~B
to answer Henk's 2004 question in the affirmative.
The main text, including the proof of Theorem~1 and the
formulation of both conjectures, can be read independently
of the appendices.

\section{One theorem and two conjectures}\label{sec:conjectures}

A set is \emph{unit separated} if distinct points are at least one unit apart.
For a nonempty compact convex set $K\subset\R^d$, let $N_d(K)$ be the largest
cardinality of a unit-separated subset of $K$.
Write $V_j$ for the intrinsic volumes in Steiner's normalization
\cite[Chapters~4--5]{Schneider}. Then $V_d$ is volume and $S_d=2V_{d-1}$
is surface area, with this convention also applying to lower-dimensional sets.
Write $N=N_3$, $V=V_3$ and $S=S_3$.

The following result gives a finite coefficient without identifying the
least one. The proof uses the local estimates for finite packings in
three dimensions from our earlier work \cite{LiuA,LiuB}. We recall these
estimates in Section~\ref{sec:input}.

\begin{theorem}[Uniform coefficient of the first intrinsic volume]\label{th:main}
There exists an absolute constant $c_0<\infty$ such that every nonempty
compact convex set $K\subset\R^3$ satisfies
\begin{equation}\label{eq:main}
 N(K)\le \sqrt2\,V(K)+\frac{1}{\sqrt3}S(K)+c_0V_1(K)+1.
\end{equation}
\end{theorem}

In particular, some finite coefficient of $V_1$ admits a uniform additive
constant. If the coefficient may vary, the smallest possible
additive constant is one, as a singleton shows.

Let $P_5$ be the regular pentagonal bipyramid with all edges of length one.
Define
\begin{equation}\label{eq:opt}
\begin{aligned}
 c_*&=\frac{13\pi}{9\left(3\pi-4\arccos\frac{1}{3}\right)}
        \ \approx\ 1.008201789268,\\
 C_*&=7-\sqrt2\,V(P_5)-\frac{1}{\sqrt3}S(P_5)-c_*V_1(P_5)
        \ \approx\ 1.002569380542.
\end{aligned}
\end{equation}

\begin{conjecture}[Exact three-dimensional Oler inequality]\label{conj:three}
Every nonempty compact convex set $K\subset\R^3$ satisfies
\begin{equation}\label{eq:conj}
 N(K)\le\sqrt2\,V(K)+\frac{1}{\sqrt3}S(K)+c_*V_1(K)+C_*.
\end{equation}
With the first two coefficients fixed, $c_*$ is the least coefficient
of $V_1$ admitting a finite uniform additive constant. At $c_*$ the
least such constant is $C_*$.
\end{conjecture}

\partitle{From the plane to higher dimensions}
Let $\rho_j$ be the optimal number density of unit-separated points in
$\R^j$. Then $\rho_1=1$, $\rho_2=\frac{2}{\sqrt3}$ and $\rho_3=\sqrt2$
\cite{OlerActa,OlerBull,Folkman,Kepler,Formal}.
In terms of intrinsic volumes, the planar Oler inequality and
Theorem~\ref{th:main} take the following forms.
\begin{equation}\label{eq:pattern}
 \begin{aligned}
 N_2(K)&\le \rho_2 V_2(K)+\rho_1 V_1(K)+1,\\
 N_3(K)&\le \rho_3 V_3(K)+\rho_2 V_2(K)+c_0V_1(K)+1.
 \end{aligned}
\end{equation}
In each line the first two terms pair $V_j$ with $\rho_j$.
In \cite[Section~1]{LiuA} we noted the corresponding
three-dimensional surface coefficient.

\begin{conjecture}[Sharp leading terms in higher dimensions]\label{conj:higher}
For each integer $d\ge4$ there exists a constant $C_d<\infty$ such
that every nonempty compact convex set $K\subset\R^d$ satisfies
\begin{equation}\label{eq:higher}
 N_d(K)\le \rho_d V_d(K)+\rho_{d-1}V_{d-1}(K)
              +C_d\sum_{j=0}^{d-2}V_j(K).
\end{equation}
The coefficients of $V_d$ and $V_{d-1}$ are both optimal.
\end{conjecture}

\partitle{Coefficients in terms of packing densities}
Let $\kappa_j$ be the volume of the unit ball in $\R^j$ and $\Delta_j$
the optimal packing density of congruent balls in $\R^j$. A ball of
radius $\frac{1}{2}$ at each point of a unit-separated set gives a packing,
so $\rho_j=\frac{2^j\Delta_j}{\kappa_j}$. The proposed coefficients of
$V_d$ and $V_{d-1}$ are therefore
\begin{equation}\label{eq:coefficients}
 a_d=\rho_d=\frac{2^d\Delta_d}{\kappa_d},\qquad
 b_d=\rho_{d-1}=\frac{2^{d-1}\Delta_{d-1}}{\kappa_{d-1}}.
\end{equation}
Equivalently, the second term is $\frac{\rho_{d-1}}{2}S_d(K)$.

\partitle{The lower intrinsic volumes}
For $d\ge2$ write
\[
 R_d(K)=\sum_{j=0}^{d-2}V_j(K),\qquad V_0(K)=1.
\]
The same $C_d$ must work for all shapes, including arbitrarily thin
sets. For $t>0$, Conjecture~\ref{conj:higher} and homogeneity give
\[
 N_d(tK)\le \rho_d t^dV_d(K)+\rho_{d-1}t^{d-1}V_{d-1}(K)
               +C_d\sum_{j=0}^{d-2}t^j V_j(K).
\]
By Steiner's formula the intrinsic volumes of a box are the elementary
symmetric functions of its side lengths. For $K_L=[0,L]\times[0,1]^{d-1}$
the sum $R_d(K_L)$ grows only linearly in $L$, since
\[
 V_j(K_L)=\binom{d-1}{j}+L\binom{d-1}{j-1}
 \qquad (1\le j\le d-2).
\]

\partitle{Why the first two coefficients cannot be reduced}
For the unit cube $I_j=[0,1]^j$, the large-cube packing limit is
\begin{equation}\label{eq:cubelimit}
 \lim_{t\to\infty}\frac{N_j(tI_j)}{t^j}=\rho_j
\end{equation}
by \cite[Theorem~2.2]{BHS}, or equivalently by
\cite[Theorem~1.1]{CS} after rescaling the separation from two to one.
Suppose that \eqref{eq:higher} holds with leading coefficients $a,b$.
For $t\ge1$ all three test sets below lie in $tI_d$, so monotonicity gives
\[
 R_d(K)\le R_d(tI_d)=\sum_{j=0}^{d-2}\binom dj t^j.
\]
For $K=tI_d$ we have $V_d(K)=t^d$ and $V_{d-1}(K)=dt^{d-1}$.
Dividing by $t^d$ and using \eqref{eq:cubelimit} gives $a\ge\rho_d$.

For $K=tI_{d-1}\times\{0\}$ we have $N_d(K)=N_{d-1}(tI_{d-1})$,
$V_d(K)=0$ and $V_{d-1}(K)=t^{d-1}$. Division by $t^{d-1}$ now gives
$b\ge\rho_{d-1}$ in the limit. The same conclusion follows using only
the full-dimensional boxes $K=tI_{d-1}\times[0,1/t]$. They contain
the flat cube and satisfy $V_d(K)=t^{d-2}$ and
$V_{d-1}(K)=t^{d-1}+(d-1)t^{d-3}$. The lower intrinsic volumes still
contribute $o(t^{d-1})$ by the common bound above.
These arguments prove the necessary lower bounds. The conjectural
assertion is the simultaneous upper bound \eqref{eq:higher}.

\partitle{Evidence for Conjecture~\ref{conj:higher} (proofs in Appendix~\ref{app:higher})}
For every translate $\Lambda$ of a unit-separated lattice, the
right-hand side of \eqref{eq:higher} bounds $\#(K\cap\Lambda)$,
with an error constant depending only on $d$. Without any lattice
assumption, \eqref{eq:higher} holds whenever the minimum width of $K$
is at most $\frac{1}{d}$. In dimension four this threshold increases
to $\frac{1}{2}$. For the standard integer lattice the argument gives
the sharper coefficients $1,1$ in Henk's question
(Corollary~\ref{app:henk}).

\section{Why these constants in dimension three?}\label{sec:conjecture}

The two examples below address different questions. A growing family
of triangular bipyramids forces the linear coefficient, whereas a
single pentagonal bipyramid forces the additive constant at that
coefficient. Neither argument uses the local estimates in
Section~\ref{sec:input}.

Set $\rho=\rho_3=\sqrt2$, $\sigma=\rho_2=\frac{2}{\sqrt3}$ and define
\[
 \mathcal E(K)=N(K)-\rho V(K)-\frac{\sigma}{2}S(K),\qquad
 C(c)=\sup_K\{\mathcal E(K)-cV_1(K)\},
\]
where $K$ ranges over all nonempty compact convex sets in $\R^3$.
Thus $C(c)$ is the best additive constant at coefficient $c$, with
$+\infty$ allowed. Conjecture~\ref{conj:three} states that
$\min\{c:C(c)<\infty\}=c_*$ and $C(c_*)=C_*$.

For the closed unit ball $\mathbb B\subset\R^3$, Steiner's formula reads
\begin{equation}\label{eq:Steiner}
 V(K+r\mathbb B)=V(K)+rS(K)+\pi r^2 V_1(K)+\frac{4\pi}{3}r^3,
 \qquad r\ge0.
\end{equation}
Thus $V_1$ is twice the mean width. It equals length on a segment
and half the perimeter on a planar convex body. For a three-dimensional convex polytope $P$,
let $\theta_e$ be the angle between the outward unit normals to the two
facets incident to an edge $e$. The cylindrical sectors along the
edges in \eqref{eq:Steiner} give
\[
 V_1(P)=\frac{1}{2\pi}\sum_e |e|\theta_e.
\]

\subsection{The triangular bipyramid forces the linear coefficient}
Reflect our tetrahedral configuration from \cite[Example~1.3]{LiuA} in
one of its faces and take the union with its reflection. Let $P_3$ be
the resulting bipyramid, formed by two regular tetrahedra of edge
length one. Fix a positive integer $m$. In each half of $mP_3$, choose
the same vertex of the common face as origin. Take the nonnegative
integer combinations of the three unit vectors along the incident
edges of that tetrahedron, with coefficient sum at most $m$.
Within one half the squared length of a difference vector is
$\frac{1}{2}\bigl(\sum_i k_i^2+(\sum_i k_i)^2\bigr)$
for integers $k_i$. This is a positive integer for a nonzero difference.
Sites strictly on opposite sides of the common face are separated by at
least $2\sqrt{\frac{2}{3}}$. Counting the sites in the common face just
once gives
\[
 n_m=2\binom{m+3}{3}-\binom{m+2}{2}
    =\frac{m^3}{3}+\frac{3m^2}{2}+\frac{13m}{6}+1 .
\]
For background on lattice point enumeration, see \cite{Betke}.
Let $\alpha=\arccos\frac{1}{3}$. The exterior angles at the six
lateral edges and the three equatorial edges are $\pi-\alpha$ and
$\pi-2\alpha$, respectively. Hence
\[
 \rho V(mP_3)=\frac{m^3}{3},\qquad
 \frac{S(mP_3)}{\sqrt3}=\frac{3m^2}{2},\qquad
 V_1(mP_3)=\frac{3m(3\pi-4\alpha)}{2\pi}.
\]
The volume and surface terms cancel the cubic and quadratic terms in
$n_m$ exactly. The remaining slope, measured in units of $V_1$, is
\[
 \frac{n_m-\rho V(mP_3)-\frac{\sigma}{2}S(mP_3)-1}{V_1(mP_3)}
 =\frac{13\pi}{9(3\pi-4\alpha)}=c_*.
\]
Since $N(mP_3)\ge n_m$, we have
$C(c)\ge1+(c_*-c)V_1(mP_3)$ for every $m$. Letting $m\to\infty$ shows that $C(c)=+\infty$ for $c<c_*$. In particular, since $c_*>\rho_1=1$, the pairing of $V_j$ with $\rho_j$ in the first two terms of (1.4) cannot be
extended to the third term in dimension three. At $c=c_*$ this family gives only the lower bound one for the additive constant.

\subsection{The pentagonal bipyramid forces a larger constant}
The circumradius and inradius of the equatorial pentagon and the height
of each pyramid in $P_5$ are, respectively,
\[
 r_5=\frac{1}{2\sin(\frac{\pi}{5})},\qquad
 a_5=\sqrt{r_5^2-\frac{1}{4}},\qquad h_5=\sqrt{1-r_5^2}.
\]
The diagonals of the pentagon have length greater than one and the two
apices are $2h_5>1$ apart. Thus the seven vertices are unit separated.
Taking scalar products of adjacent facet normals gives the exterior angles
at an equatorial edge and a lateral edge,
\[
 \theta=\arccos\frac{h_5^2-a_5^2}{h_5^2+a_5^2},\qquad
 \psi=\arccos\frac{h_5^2\cos(\frac{2\pi}{5})+a_5^2}{h_5^2+a_5^2}.
\]
Consequently,
\[
 V(P_5)=\frac{5a_5h_5}{3},\qquad S(P_5)=\frac{5\sqrt3}{2},\qquad
 V_1(P_5)=\frac{5\theta+10\psi}{2\pi}.
\]
Using just the seven vertices in the definition of $C(c_*)$ yields
\[
 C(c_*)\ge 7-\frac{5\sqrt2\,a_5h_5}{3}-\frac{5}{2}
           -c_*\frac{5\theta+10\psi}{2\pi}
       = C_* \approx 1.002569380542>1.
\]
Thus both lower bounds in Conjecture~\ref{conj:three} are necessary.
What remains open is the upper bound \eqref{eq:conj}, including the
finiteness of $C(c_*)$.

\partitle{Evidence for Conjecture~\ref{conj:three} (proofs in Appendix~\ref{app:three})}
For a finite unit-separated set $X$ with $K=\conv X$, write
\[
 R(X)=\#X-\sqrt2\,V(K)-\frac{1}{\sqrt3}S(K)-c_*V_1(K).
\]
If $X$ consists of all vertices of a face-to-face tiling of $K$ by
regular tetrahedra and octahedra of edge length one, then $R(X)\le1<C_*$, with
equality precisely when $K$ is congruent to $mP_3$ for some positive
integer $m$. The configurations in $mP_3$ constructed above and the
seven vertices of $P_5$ are strict local maximizers of $R$ at their
respective cardinalities, up to rigid motions.

\section{A uniform bound in dimension three}\label{sec:uniform}

For background on finite packings and boundary effects,
see \cite{BHW,HenkWills}. We studied the sharp surface term in
\cite[Theorem~1.1]{LiuA}. In our subsequent preprint
\cite[Theorem~A]{LiuB}, we stated that if
$r_-\mathbb B\subset K\subset r_+\mathbb B$ up to translation, with
$0<r_-<r_+$, then
\[
 N(tK)\le \rho t^3 V(K)+\frac{\sigma}{2}t^2S(K)+C(r_-,r_+)t,\qquad t\ge1.
\]
Normalizing the diameter leaves the inradius free to approach zero.
Our uniform finite bound in \cite[Eq.~(1.3)]{LiuB} uses the larger
surface coefficient $\frac{\sqrt[4]{2}}{\sqrt\pi}$.
Neither bound gives~\eqref{eq:main}.

\partitle{Reduction to polytopes}
Let $X$ be a nonempty unit-separated subset of $K$. Since $K$ is compact,
$X$ is finite. Put $P=\conv X$ and $D=\diam P$.
Monotonicity of the intrinsic volumes under inclusion gives $V_1(P)\ge D$
by considering a diameter segment. If $\#X\ge2$, then $D\ge1$.
It therefore suffices to prove
\begin{equation}\label{eq:D}
  2\bigl(\#X-\rho V(P)\bigr)\le \sigma S(P)+C(1+D)
\end{equation}
for every three-dimensional convex polytope $P$ and every unit-separated
$X\subset P$, with $C$ independent of the number of faces, the dihedral
angles and the aspect ratio. For planar $P$, the first line of \eqref{eq:pattern} gives
$N(P)\le\frac{\sigma}{2}S(P)+V_1(P)+1$. On a segment the bound follows
by direct counting.
Throughout the proof we write $J=1+D$. Constants in $O$-estimates are
independent of the configuration, its size and its shape. Subscripts
indicate additional fixed parameters on which they may depend.

\partitle{Plan of the proof}
The difficulty is that two boundary sheets may stay a bounded distance
apart over an area of order $D^2$. We cut out a convex region $Q$ to which
our single-wall argument applies. We make the cut using two bounding
graphs of controlled slope. A bound on the vertical chord length alone
would not control the heights of sites in adjacent columns. Sections
\ref{sec:geometry} and~\ref{sec:single} justify this reduction. Over the
remaining columns we use the actual boundary graphs, planar cell estimates
and periodic reflection (Sections~\ref{sec:slab} and~\ref{sec:thin}).
This argument concerns dimension three only.

\section{Local estimates used in the proof}\label{sec:input}

We state explicitly the results we use from our earlier preprints
\cite{LiuA,LiuB}. In particular, we use the transfer of Hales's
scoring inequalities to finite configurations established in
\cite[Lemmas~9.1 and~9.2]{LiuA}. For background on the Marchal decomposition, weighted
kissing bounds and the scoring inequalities, see \cite{Marchal,HalesBook}.

\subsection{Finite local balance}

Write $\lambda_k$ for $k$-dimensional Lebesgue measure and
$\mu_Y=\sum_{p\in Y}\delta_p$ for the counting measure of $Y$.
Let $(x)_+=\max(x,0)$ and set
\begin{gather*}
 R=\frac{1}{\sqrt2},\qquad f(\ell)=\frac{(1.26-\ell)_+}{0.26}\quad(\ell\ge1),
 \qquad \kappa_Y(p)=12-\sum_{q\in Y\setminus\{p\}} f(|p-q|),\\
 \alpha=\arccos\frac{1}{3},\qquad \omega_0=3\alpha-\pi,\qquad
 b=\frac{6\omega_0-\pi}{3(4\pi-20\omega_0)},\qquad
 \tau=\frac{\rho R}{3}-\frac{1+12b}{4\pi R^2}.
\end{gather*}
Then $0.03594<b<0.03595$ and $\tau>0.10553$. The weighted kissing
bound gives $\kappa_Y(p)\ge0$ for every site of a unit-separated set.
We call $\kappa_Y(p)$ the \emph{contact deficit} at $p$.
See \cite[Eqs.~(2.2)--(2.3)]{LiuA} and \cite[Lemma~6.95]{HalesBook}.

By \cite[Propositions~2.1 and~3.2]{LiuB}, each finite unit-separated
set $Y$ admits a nonnegative measure $\Del_Y$ and a family $\Fam_Y$ of
signed measures $\nu$ with marks $c_\nu$ such that
\begin{equation}\label{eq:balance}
 \mu_Y-\rho\lambda_3+\Del_Y=\sum_{\nu\in\Fam_Y}\nu,\qquad
 \nu(1)=0,\qquad \Del_Y\ge b\sum_{p\in Y}\kappa_Y(p)\delta_p.
\end{equation}
The measure identity in \eqref{eq:balance} holds on bounded Borel sets.
Here $\nu(g)=\int g\dd\nu$. There is an absolute constant $a\ge10$
such that $\supp\nu\subset B_a(c_\nu)$. The total variation of each term
and the number of marks in any unit ball are uniformly bounded. The
terms marked in a region depend only on the sites in its $a$-neighborhood.
The construction commutes with Euclidean isometries.

Before our regrouping in \cite[Proposition~3.2]{LiuB}, the nonnegative
measure contains, in addition to the contact deficit atoms, the two terms
\[
 \rho\lambda_3\!\restriction_{\R^3\setminus U_Y}
 +\tau\calH^2\!\restriction_{\partial U_Y},\qquad U_Y=Y+R\mathbb B.
\]
The regrouping leaves the contact deficit atoms in place. It moves
each portion of the other two measures by less than two, since it moves
mass within a chamber to the mean of its vertices. We shall use this
property in Section~\ref{sec:slab}. Locality extends both the property
and \eqref{eq:balance} to locally finite infinite packings. Indeed, on
each bounded region we may first truncate the packing to a sufficiently
large neighborhood and then restrict all measures to the original region.

\subsection{Shallow sites and allocation at one wall}

As in \cite[Sections~3--5]{LiuA} and \cite[Eq.~(3.1)]{LiuB}, we define
for $0\le s\le\frac{1}{2}$
\begin{equation}\label{eq:weights}
\begin{gathered}
 \gamma(s)=\sqrt{1-s^2},\qquad r(s)=2\gamma(s)-1,\qquad
 \omega(s)=\gamma(s)(1-\gamma(s)),\\
 W(s)=r(s)^2-0.004\min\left(1,\frac{(s-0.391)_+}{0.009}\right),\qquad
 A(s)=1-W(s)+0.10s.
\end{gathered}
\end{equation}
The function $W$ decreases from $W(0)=1$. We will use
$1-W(s)\le0.95s$. Indeed,
\[
 1-r(s)^2=2s^2-2(1-\gamma(s))^2
 \le 2s^2-\frac{s^4}{2}\le \frac{15}{16}s,
\]
since $2s-\frac{s^3}{2}$ increases on this interval. The correction
in $W$ is at most $\frac{0.004}{0.391}s<\frac{s}{80}$ for $s>0$.

Let a closed half-space contain a finite unit-separated set $X$.
Write $s(p)$ for the distance of $p$ from its bounding plane and $T$
for reflection in that plane. Set
\[
 I=\left\{p\in X:s(p)<\frac{1}{2}\right\},\qquad
 Y=X\cup T(X\setminus I).
\]
The sites in $I$ are called \emph{shallow}. The set $Y$ is unit separated.
By \cite[Lemma~3.1 and Proposition~3.2]{LiuB} there are nonnegative
measures $\xi_p$, $p\in I$, satisfying
\begin{equation}\label{eq:allocation}
 \sum_{p\in I}\xi_p\le\Del_Y,\qquad
 \xi_p(1)\ge A(s(p)),\qquad \supp\xi_p\subset B_5(p).
\end{equation}
For two walls we need separate lower bounds on the contact and geometric
terms from \cite[Lemmas~3.2, 3.3 and~5.1]{LiuA}. We give the details in
Section~\ref{sec:slab}.

\subsection{Projected cells and rigidity at zero deficit}

Put $B(m)=m\tan(\frac{\pi}{m})$ for $m\ge3$. We use the polygon estimate
\begin{equation}\label{eq:poly}
 \frac{1}{4} B(m)r(s)^2\ge\frac{1}{\sigma}W(s)+0.0235(6-m),
 \qquad m\in\Z,\quad m\ge3,\quad 0\le s\le\frac{1}{2}.
\end{equation}
At $s=0$, equality holds only for $m=6$.
See \cite[Eq.~(4.5)]{LiuA} and \cite[Section~4.3]{LiuB}.
We use power diagrams with weights $\omega(s)$, in the terminology of
\cite{Power}.

A \emph{Barlow packing} is a doubly infinite stack of complete triangular
lattices of unit edge length with layer spacing $\sqrt{\frac{2}{3}}$.
Each successive layer occupies one of the two classes of triangular holes
in the preceding layer \cite{Conway}. We use two properties of these
packings from \cite[Corollary~5.2 and Lemma~3.3]{LiuB}.

\begin{enumerate}
\item If an infinite unit-separated set contains a complete unit triangular
lattice and every site has zero contact deficit, the set is a Barlow packing.

\item There is an absolute $\varepsilon_0>0$ with the following property.
Suppose that a configuration matches a Barlow packing within
$\varepsilon_0$ on a ball of radius greater than $10+2a$. Matching means
that each site of either set in the ball has a partner in the other set
within the stated distance. The partner may lie just outside the ball.
After reducing the radius by $10+2a$, all marked terms come from
tetrahedral or octahedral chambers matched with those of the model.
Each such chamber contributes one signed term, marked at the arithmetic
mean of its vertices \cite[Proposition~3.2]{LiuB}. Thus vertical
displacements of the vertices leave the horizontal projection of the
mark unchanged.
If two configurations match the same model and corresponding vertices
of a pair of chambers are displaced by at most $v$, then the marks differ
by $O(v)$ and, for every bounded Lipschitz function $\varphi$,
\begin{equation}\label{eq:stable}
 |\nu(\varphi)-\nu'(\varphi)|\le C v
 \bigl(\|\varphi\|_\infty+\Lip\varphi\bigr).
\end{equation}
\end{enumerate}

To obtain \eqref{eq:stable} from \cite[Eqs.~(3.4)--(3.5)]{LiuB},
compare the locations and coefficients of the atoms and the volume of
the symmetric difference of the two chambers. The threshold
$\varepsilon_0$ ensures that the chambers can be paired. The factor $v$
measures the displacement between the two actual configurations.

For the convex region $Q$ we also use our arguments from
\cite[Sections~4.2--6]{LiuB}. Section~\ref{sec:single} supplies a
replacement for the flatness estimate in Lemma~4.1 of that paper and
tracks its use in the proof.

\section{A convex cut and the thin region}\label{sec:geometry}

Let $P$ be a three-dimensional convex polytope and $X\subset P$ a unit-separated
set. Place a diameter along the interval
$[0,D]$ on the first coordinate axis. Choose a point of $P$ farthest from
this axis and denote its distance from the axis by $w$. Take the plane of
the three points as the horizontal plane and orient the second axis toward
the third point. Write $x=(y,z)$ and $\pr x=y$. Then
\[
 P=\{(y,z):y\in\Omega,\ l(y)\le z\le u(y)\},\qquad h(y)=u(y)-l(y).
\]
We have $\Omega\subset [0,D]\times[-w,w]$ and $|z|\le w$ on $P$.
Here $\Omega=\pr P$. The function $l$ is convex, and $u$ and $h$ are concave.

\begin{lemma}[Total variation of the two graphs in the thin region]\label{lm:gradient}
For every $T>0$,
\begin{equation}\label{eq:gradient}
 \int_{\{y\in\Omega:h(y)\le T\}}(|\nabla l|+|\nabla u|)\dd y\le C T D .
\end{equation}
\end{lemma}
\begin{proof}
Divide the horizontal coordinates by $D$ and $w$, respectively, and work
temporarily in the resulting coordinates. The horizontal triangle determined
by the three chosen points has unit base, unit altitude and bounded perimeter.
It therefore contains a disk $B$ whose radius has an absolute positive lower
bound. At a common point of differentiability $y$, the affine tangent
functions $L$ of $l$ and $U$ of $u$ satisfy $L\le0\le U$ on $B$.
If $h(y)\le T$, then for $v\in B$,
\[
 U(v)-L(v)=h(y)+\nabla h(y)\cdot(v-y)\le T+C|\nabla h(y)|.
\]
Bounding the oscillation of each affine function on $B$ gives
$|\nabla l|+|\nabla u|\le C(T+|\nabla h|)$. On each line parallel to a
coordinate axis, $\min(h,T)$ is concave and takes values in $[0,T]$.
Its total variation is at most $2T$. Integration along these lines yields
a bound of $O(T)$ in the rescaled coordinates. Returning to the original
coordinates multiplies the integrals of the absolute values of the two
partial derivatives by $w$ and $D$, respectively. Since $w\le D$, the
claim follows.
\end{proof}

\subsection{Bounding graphs of controlled slope}

For $y\in\R^2$ put
\[
 U(y)=\max_{(v,z)\in P}\bigl(z-4\|y-v\|_1\bigr),\qquad
 L_0(y)=\min_{(v,z)\in P}\bigl(z+4\|y-v\|_1\bigr),\qquad
 \bar h=U-L_0 .
\]
The hypograph of $U$ and the epigraph of $L_0$ are projections of
polyhedra. Thus $U,-L_0$ are concave and piecewise affine. Both are
$4$-Lipschitz for the $\ell^1$ norm, and $L_0\le l\le u\le U$ on $\Omega$.
At a contact with an upper supporting plane whose two slope
components have absolute value at most four, $U$ agrees with $u$.
Indeed the supporting plane bounds every term in the maximum there.
The same holds for $L_0$ at a lower contact.

Fix $T\ge100$. If $\max_\Omega \bar h>T$, let
\[
 \Omega'=\{y\in\Omega:\bar h(y)\ge T\},\qquad
 Q=P\cap\pr^{-1}(\Omega').
\]
Otherwise take $\Omega'=Q=\varnothing$. In the first case $Q$ is a
three-dimensional convex polytope. In either case every unit grid square meeting
$\Omega\setminus\Omega'$ lies under a vertical range of length at most
$T+16$ in $P$. To see this, take a point of the square with $\bar h\le T$
and use the Lipschitz bounds on both graphs throughout the unit square.
The same argument gives a bound $T+O(r+1)$ over a horizontal disk of
radius $r$ meeting $\{\bar h\le T\}\cap\Omega$.

\begin{lemma}[Partition]\label{lm:partition}
There are unions $E_0,E_1$ of closed unit grid squares in
$\Omega\setminus\Omega'$ with disjoint interiors and the following properties.
\begin{enumerate}
\item On each selected square both original graphs have slope at most
$0.01$. We have $h\le0.65$ on $E_0$ and $0.65\le h\le T$ on $E_1$.
The total number of boundary edges is $O_T(J)$.
\item The columns over $E_0,E_1$, together with $Q$, omit only $O_T(J)$
sites. A strip of any fixed width about $\partial E_0\cup\partial E_1$
also contains only $O_T(J)$ sites in projection, with the constant
depending on the width. Moreover,
\[
 S(Q)+2|E_0|+2|E_1|\le S(P)+O_T(J)
\]
with $S(\varnothing)=0$.
\item For each fixed $M>0$ sum over unit grid squares $F$ in either
$E_t$ at distance greater than $2M+10$ from $\partial E_t$. Then
\[
 e_F(M)=\sup_{F+B_M^2}(|\nabla l|+|\nabla u|),\qquad
 \sum_F e_F(M)=O_{T,M}(J).
\]
Here $B_M^2$ denotes the planar disk of radius $M$ and the supremum
is taken over differentiability points.
\end{enumerate}
\end{lemma}

\begin{proof}
Select every unit grid square in $\Omega\setminus\Omega'$ at distance
at least two from $\partial\Omega$ that meets the slope and height
requirements. Assign $h\equiv0.65$ to the first class and count sites
on common edges only once. Fixed-width strips about the boundaries of
$\Omega,\Omega',\{h\ge0.65\}$ and $\{h>0.65\}$ meet $O(J)$ unit squares
by convexity and the perimeter bound $\pi D$.

Away from these strips, a square can fail only the slope test.
For a nonzero subgradient $p$ of a convex function $v$ at $y$,
monotonicity of subgradients gives $|\nabla v|\ge\frac{1}{2}|p|$
almost everywhere in the unit sector at $y$ of axis $p$ and half-angle
$\frac{\pi}{3}$. Applying this to $l,-u$ and using \eqref{eq:gradient}
and bounded overlap proves that only $O_T(J)$ squares fail the test.
This proves the edge count. The same argument starting at points
approaching the supremum in $F+B_M^2$ proves the last assertion, since
the sectors stay in $E_t$ and the overlap is bounded in terms of $M$.

The vertical range bound and separation now control sites over the omitted
squares and in the boundary strips. The only new surface of $Q$ lies over
$\partial\Omega'$ where $\bar h=T$. It has area at most $T\pi D$, since the
vertical fibers there have length at most $T$. The two original sheets
over the selected squares have combined area at least $2|E_0|+2|E_1|$
and are absent from $Q$. This gives the asserted area bound.
\end{proof}

\section{The single-wall estimate on the convex part}\label{sec:single}

Fix $A\ge 50$, let $R_0=10A$ and set $T=1000A$ in the construction of
Section~\ref{sec:geometry}. Assume $Q\ne\varnothing$. The convex cut lets us use our power diagram on the entire boundary of
$Q$ and retain the full partition of unity in the reflection argument.

\begin{lemma}[Summable flatness]\label{lm:flat}
For $j\in\Z^3$ with $\dist(j,\partial Q)\le A$, there are errors
$e_j\ge0$ with $\sum_j e_j=O_A(J)$. When $e_j$ is sufficiently small,
the boundary in $B_A(j)$ is a graph over any supporting plane touching
there. The height, slope and variation of the unit normals are
$O_A(e_j)$. The corresponding signed heights, reflections and folds
differ by $O_A(e_j)$ in this ball, and points of the inward half-space
in the ball lie within $O_A(e_j)$ of $Q$.
\end{lemma}

\begin{proof}
Assign error one to exceptional indices. We first discard those whose
horizontal projections lie within $R_0$ of
$\Gamma=\{y\in\Omega:\bar h(y)=T\}$. Since $\max_\Omega \bar h>T$, concavity gives
$\Gamma\subset\partial\Omega'$. Indeed, from an interior point at level
$T$ one could extend a segment from a higher point a little farther,
contradicting concavity. There are $O_A(J)$ such indices by the perimeter
bound and the vertical range estimate of Section~\ref{sec:geometry},
using $\dist(j,Q)\le A$. Every contact in $\overline B_{R_0}(j)$
for any remaining index is locally a contact of $P$.

Choose two outward unit normals $n,m$ at contacts in this closed ball
that realize the diameter of the set of normals. Such a pair exists by
compactness. We distinguish two cases.

\partitle{Normals with $\lvert n+m\rvert\ge\frac{1}{4}$}
Choose an axis from a fixed finite $\frac{1}{16}$-net of the unit sphere
within $\frac{1}{16}$ of $\frac{n+m}{|n+m|}$. Its scalar products with
$n,m$ are both at least $\frac{1}{16}$. For each axis use coordinates
$(x,z')$ with $z'$ along that axis. The selected supporting planes in
this group have equations $z'=-a(x)$ with $a$ affine of slope at most
$16$. Their functions $a$ have a common convex upper envelope $v=\max a$,
with $\Lip v\le16$. Each $a$ attains the maximum at the projection of
its contact, since all its competitors bound $P$ from above in $z'$.

Round the projection of $j$ to a nearest $k\in\Z^2$ in these coordinates.
Each $k$ occurs $O_A(1)$ times, since $j$ lies within $O_A(1)$ of
$(k,-v(k))$. Put $r=R_0+2$, $M=\lceil4r\rceil$ and
\[
 D_v(k)=\sum_{i=1}^2
  \bigl(v(k+M e_i)+v(k-M e_i)-2v(k)\bigr),
\]
where $e_1,e_2$ are the coordinate vectors. Subtract a supporting affine
function at $k$, leaving $D_v(k)$ unchanged and making $v\ge0$, $v(k)=0$.
For any subgradient $p$ of the adjusted function at $x\in B_r^2(k)$,
one of the four values $v(k\pm M e_i)$ is at least
$|p|(\frac{M}{\sqrt2}-r)$, by the supporting inequality.
Thus the difference of the two selected slopes is at most
$\frac{C D_v(k)}{r}$. The same bound holds for $|n-m|$ by normalization of
the vectors $(\nabla a,1)$.

All $k$ lie in a lattice square of side $O_A(J)$. The differences are
nonnegative. On summing in direction $e_i$ along a row, only the first
and last $M$ increments of step $M$ remain, with total absolute value
at most $32M^2$ by the original Lipschitz bound. Summing over rows and
the finite set of axes proves $\sum_j |n-m|=O_A(J)$ in this case.

\partitle{Normals with $\lvert n+m\rvert<\frac{1}{4}$}
Choose $i$ with $|n_i|\ge\frac{1}{\sqrt3}$. The two $i$th components
have opposite signs and absolute values greater than $\frac{1}{4}$.
If $i=3$, the upper and lower supporting planes have slopes of norm at
most $\sqrt{15}<4$. Thus the bounding graphs agree with the true graphs
at the respective contacts. At the upper contact projection $y$ we obtain
\[
 \bar h(y)\le 2R_0+8\sqrt2\,R_0<T,
\]
using the Lipschitz bound for $L_0$ and the distance between the contacts.
This contradicts $y\in\Omega'$.

For $i=1,2$ put $P'=P+(2R_0+3)\mathbb B$. The unit cube centered at
$j$ lies in $P'$. Moving the two supporting planes outward by $2R_0+3$
shows that every $i$-parallel chord of $P'$ meeting the cube has length
at most $M_0=C R_0$, since both normal components exceed $\frac{1}{4}$
in absolute value. If $H$ denotes the maximum chord length and $F_0$
the projection area, the volume of all chords of length at most $M_0$
is at most $\frac{2M_0^2 F_0}{H}$. For $M_0<H$, contract the projection
toward a maximizer by the factor $1-\frac{M_0}{H}$. Concavity of the
chord length puts the short chords outside the contracted region,
up to equality, handled by increasing $M_0$ slightly and taking a limit.
For $M_0\ge H$ the estimate is immediate.

For $i=1$, $H\ge D+2(2R_0+3)$ and $F_0=O_A((w+1)^2)$.
For $i=2$, the initial horizontal triangle gives a chord of length $w$,
so $H\ge w+2(2R_0+3)$ and $F_0=O_A(J(w+1))$. In either case
$\frac{F_0}{H}=O_A(J)$. Disjoint cube interiors therefore allow us to
discard all these indices at cost $O_A(J)$.

\partitle{Local graphs}
For the remaining indices take $e_j=|n-m|$. When this is small, all
normals make a small angle with the normal of any chosen local support.
Starting at a nearest boundary point to $j$, continue the graph over
that support through a projected radius $3A$. Its slope is at most
$2e_j$, so it stays in the larger ball. An earlier end of the projection
would give a normal parallel to the support, and a second sheet would
give a normal pointing to the opposite side. Both are impossible.
For any two contacts $x,x'$ with normals $n',m'$ we have
$0\le n'\cdot(x-x')\le |n'-m'|\,|x-x'|$. This bounds the heights.
The claims for the maps and the inward half-spaces follow by reflection
and projection along the normal.
\end{proof}

\subsection{Application of the single-wall argument}

We record precisely how the preceding lemma fits into our proof of
\cite[Theorem~A]{LiuB}. For a sufficiently large absolute integer $L$,
take $A=100L$. Then
\begin{equation}\label{eq:single}
 2\bigl(\#(X\cap Q)-\rho V(Q)\bigr)\le\sigma S(Q)+O_L(J).
\end{equation}
We apply the argument to the entire domain $Q$.
Lemma~\ref{lm:flat} supplies every conclusion of
\cite[Lemma~4.1]{LiuB} at the required scale, with $O_A(J)$ in place of
the shape-dependent error. For clarity, the following are the uses of
that replacement.

We use our notation from \cite[Sections~4 and~6]{LiuB}. Let $\mathcal B$ be
the sum of the auxiliary count, cell area surpluses and shallow depths
in \cite[Eq.~(4.5)]{LiuB}. Let $\mathcal F,\mathcal T,Z_0$ be the sums of the signed
terms, the nonnegative losses and the shallow counts in the folded
windows of \cite[Eq.~(6.1)]{LiuB}. Boundary windows use $X\cap Q$ and reflect its
deep sites as in \eqref{eq:allocation}. Interior windows carry weight two. The power cells are drawn
on the closed surface $\partial Q$. The errors in the cell bounds of
\cite[Lemma~4.2]{LiuB} and the volume gaps in \cite[Eq.~(6.1)]{LiuB} sum to
$O_L(J)$ by Lemma~\ref{lm:flat}, since the number of sites per fixed
ball is bounded. Excluding any fixed enlargement of the large-error
indices has the same cost. Hence \cite[Eq.~(6.1) and Lemma~6.1]{LiuB} give
\begin{align}
 2\bigl(\#(X\cap Q)-\rho V(Q)\bigr)
   &=\mathcal F-\mathcal T+Z_0+O_L(J),\label{eq:singleid}\\
 Z_0-0.96\mathcal T&\le \sigma S(Q)-0.04\mathcal B+O_L(J).
 \label{eq:reserve}
\end{align}

For the signed terms, Lemma~6.2 of \cite{LiuB} gives exact cancellation
in the interior and a bound $\frac{C}{L}$ per fine index by zero mass.
Its exterior exceptions and the errors in \cite[Eq.~(6.3)]{LiuB} are controlled by
Lemma~\ref{lm:flat}. The local rigidity criterion of \cite[Proposition~5.3]{LiuB}
uses only a fixed ball, so its radius and thresholds are independent
of the shape of $Q$. For indices with large local loss, \cite[Eq.~(6.4)]{LiuB} bounds
their number by $C(\mathcal B+\mathcal T)$ by bounded overlap.
At the other indices \cite[Lemma~6.3]{LiuB} bounds the signed terms by the summable
comparison errors in \cite[Eq.~(6.3)]{LiuB}. Hence, as in \cite[Eq.~(6.2)]{LiuB},
\[
 |\mathcal F|\le\frac{C_{\rm s}}{L}(\mathcal B+\mathcal T)+O_L(J).
\]
Here $C_{\rm s}$ uses only the local rigidity constants and the bounds on the
marked measures. We choose $L$ after these constants, with
$L\ge6912$ and $\frac{C_{\rm s}}{L}\le0.02$, subject also to the fixed
lower bound in \cite[Section~6]{LiuB}. Only the $O_L(J)$ term uses
the constants in the flatness lemma. This and \eqref{eq:singleid}--\eqref{eq:reserve} give \eqref{eq:single} without any restriction on the inradius of $Q$.

\Needspace{9\baselineskip}
\section{Periodic reflection and simultaneous allocation in a slab}\label{sec:slab}

Let $X\subset\R^2\times[0,d]$ be finite and unit separated, with $d\ge0.65$.
For $p=(y_p,z_p)$ put $s_-(p)=z_p$, $s_+(p)=d-z_p$ and define
\[
 P_\pm=\left\{p\in X:s_\pm(p)<\frac{1}{2}\right\},\quad
 M=P_-\cap P_+,\quad B_\pm=P_\pm\setminus M,\quad
 G=X\setminus(P_-\cup P_+).
\]
Write $B_0=B_-\cup B_+$ and $s_p=s_\pm(p)$ on $B_\pm$. A site in $M$
receives area in both power diagrams but needs only one image per period.
This surplus will cover the extra contacts created by reflection.

Form the periodic set $Y$ by keeping the horizontal coordinates and
using the following sets of heights modulo $2d$ for each site $p$
\[
 Z_p=\begin{cases}
 \{z_p\} & p\in B_-\cup M,\\
 \{-z_p\} & p\in B_+,\\
 \{z_p,-z_p\} & p\in G.
 \end{cases}
\]
The $1$-Lipschitz fold $z\mapsto\dist(z,2d\Z)$ recovers the original heights.
Images of the same site are also separated by at least one, since $2d>1$
and both depths of a deep site are at least $\frac{1}{2}$. Thus $Y$ is
unit separated even if we change any of the signs outside $G$.

For a nonnegative compactly supported Lipschitz function $g$ on $\R^2$, put
\[
 \Del^{\rm per}_Y(g)=
 \int_{\R^2\times[0,2d)}g(y)\dd\Del_Y(y,z),\qquad
 g_p=g(y_p),\qquad \ell=\Lip(g).
\]
Let $J_g=\{p\in X:\dist(y_p,\supp g)\le10\}$. Sums over $\pm,p$ run over
both signs and $p\in P_\pm$, counting $M$ twice.

\begin{lemma}[Periodic allocation]\label{lem:slaballocation}
There is an absolute constant $C$ such that
\begin{equation}\label{eq:slaballocation}
\begin{aligned}
 &\sum_{\pm,p}g_p\bigl(1-W(s_\pm(p))\bigr)-\sum_{m\in M}g_m\\
 &\qquad\le 0.96\,\Del^{\rm per}_Y(g)
      -0.02\sum_{\pm,p}s_\pm(p)g_p
      +C\ell\sum_{\pm,p:\ p\in J_g}s_\pm(p).
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
For distinct $p,q\in X$ let $J_{pq}=f(|p-q|)$. For $p\in B_\pm$ let
$T_p$ denote reflection in its wall, $D_{pq}=f(|T_p p-q|)$ and
\[
 (c_{pq},a_{pq})=
 \begin{cases}
 (J_{pq},0) & q\in P_\pm,\\
 (2D_{pq},J_{pq}-D_{pq}) & q\notin P_\pm.
 \end{cases}
 \qquad C_p=b\left(12-\sum_{q\ne p}c_{pq}\right).
\]
Set $a_{pq}=0$ for $p\notin B_0$. Here $C_p$ is the contact term for a
single reflection. The correction $a_{pq}$ will enter antisymmetrically.

For $p\in B_0$ center an open ball $D_p$ of radius $\frac{1}{2}$ at
the omitted image $p'$ at distance $2s_p$ from the retained representative
(the two coincide if $s_p=0$). The fold and $2(d-s_p)\ge1$ show that
all other images are at distance at least one from $p'$ and that the balls $D_p$ and
their periodic translates are pairwise disjoint. With $U_Y=Y+R\mathbb B$,
the single-wall estimate gives
\begin{equation}\label{eq:exclusive-point}
 C_p+E_p\ge A(s_p),\quad
 E_p=\rho\,\vol(D_p\setminus U_Y)+\tau\,\calH^2(D_p\cap\partial U_Y).
\end{equation}
Indeed, our bound for $C_p$ in \cite[Eq.~(3.4) and Lemmas~3.2--3.3]{LiuA}
applies to the original sites. Our geometric bound in
\cite[proof of Lemma~5.1, Eqs.~(5.2)--(5.6)]{LiuA} uses only unit
separation, the distinguished center at distance $2s_p$ and the fact that all other centers are
at distance at least one from $p^\prime$. In particular, replacing the retained
representative by $p'$ permits the weighted kissing bound there. Hence the
same geometric estimate holds for the periodic set.

Put $u_p=(g_p-5\ell)_+$, giving each image its original site's weight.
By \cite[Propositions~2.1 and~3.2]{LiuB},
\begin{equation}\label{eq:slab-loss}
 \Del^{\rm per}_Y(g)\ge K_u+\sum_{p\in B_0}u_p E_p,\qquad
 K_u=b\sum_{v\in Y\bmod 2d}u_v\kappa_Y(v).
\end{equation}
Indeed, the contact atoms stay fixed, and the disjoint sources of $E_p$
start within $\frac{3}{2}$ of the retained representative and move by less
than two. Thus $g\ge u_p$ at their destinations. Tracking sources before
passing to translation orbits avoids double counting.

\partitle{Contact comparison}
For $p\in B_0$, let $L_{pq}$ be the total $f$-weight from its representative
to all images of $q\ne p$. We claim
\[
 L_{pq}\le c_{pq}+a_{pq}-a_{qp}
        +2(1-d)_+J_{pq}\mathbf1_{\{q\in M\}} .
\]
The candidate vertical distances are $|z_p-z_q|$, $2d-|z_p-z_q|$
for equal signs, and $z_p+z_q$, $2d-z_p-z_q$ for opposite signs.
All others, including self-translates, are at least $2d>1.26$.
For $p\in B_\pm$ and $q$ in $B_\pm$, $B_\mp$ or $G$,
the respective totals are $J_{pq}$, $D_{pq}+D_{qp}$ and $J_{pq}+D_{pq}$,
exactly $c_{pq}+a_{pq}-a_{qp}$. Indeed, in the equal-sign cases here
$d-|z_p-z_q|\ge\frac{1}{2}$, so the second distance increases the squared
distance by at least $2d$. For $q\in G$, reflection in the wall opposite
$p$ increases it by at least $4\cdot\frac{1}{2}\cdot\frac{1}{2}=1$.

For $q\in M$ put $s=\min(z_q,d-z_q)$. One weight is at most $J_{pq}$
by folding. The other has squared distance increased by
$4d(d-z_q+z_p)$ if $p\in B_-$ and $4z_pz_q$ if $p\in B_+$, both at least
$2s$. The convex function $x\mapsto f(\sqrt{|p-q|^2+2x})$ on
$[0,\frac{1}{2}]$ has endpoint values $J_{pq},0$. The extra weight is
therefore at most $(1-2s)J_{pq}\le2(1-d)J_{pq}$.

If $q\in G$, then $M$ is empty. At each representative $q^+,q^-$
the deep sites contribute the same weight $H_q$. Temporarily give all
shallow sites positive signs. The weighted kissing bound at $q^+$ gives
$H_q+\sum_{p\in B_0}J_{pq}\le12$. After restoring the signs, the shallow
weight at the two representatives totals $\sum_{p\in B_0}(J_{pq}+D_{pq})$.
Subtracting this sum from $2(12-H_q)$ yields
$\kappa_Y(q^+)+\kappa_Y(q^-)\ge\sum_{p\in B_0}a_{pq}$.

Sum these estimates, discarding the nonnegative deficits on $M$. The
antisymmetric terms combine with the deep-site bound to give
\[
 K_u\ge\sum_{p\in B_0}u_p C_p
    +b\sum_{p\ne q}(u_q-u_p)a_{pq}
    -2b(1-d)_+\sum_{p\in B_0,\,m\in M}u_p J_{pm}.
\]
If $J_{pq}=0$, then $a_{pq}=0$ by folding. For $J_{pq}>0$ we have $|u_p-u_q|\le1.26\ell$, and if the weights differ
both sites belong to $J_g$. Each site has boundedly many such neighbors,
and $0\le a_{pq}\le\frac{2s_p}{0.26}$ by the Lipschitz bound on $f$ for $p\in B_0$. In the last sum
replace $u_p$ by $u_m$ and use $\sum_p J_{pm}\le12$ over $p\in B_0$.
Since $s_-(m)+s_+(m)=d\ge0.65$, both errors are covered by
\begin{equation}\label{eq:slab-price}
 K_u\ge\sum_{p\in B_0}u_p C_p
   -24b(1-d)_+\sum_{m\in M}u_m
   -C\ell\sum_{\pm,p:\ p\in J_g}s_\pm(p).
\end{equation}

Combining \eqref{eq:exclusive-point}--\eqref{eq:slab-price}, we can replace
$u_p A(s_p)$ by $g_p A(s_p)$ within the same error since $A(s)\le1.05s$.
The bound $1-W(s)\le0.95s$ gives $0.96A(s)\ge1-W(s)+0.02s$. For $m\in M$,
write $s=s_-(m)$ and $t=s_+(m)$. Since $s+t=d<1$ and $24b<1$,
\[
 W(s)+W(t)-1\ge (1-d)+0.05d
 \ge 0.96\cdot24b(1-d)+0.02d .
\]
Together with $u_m\le g_m$ this proves \eqref{eq:slaballocation}.
\end{proof}

\section{The thin region and the proof of the theorem}\label{sec:thin}

Write $y_p=\pr p$. For $t=0,1$ put $X_t=\{p\in X:y_p\in E_t\}$,
$n_t=\#X_t$ and $v_t=\int_{E_t}h(y)\dd y$. Our aim is to prove
\begin{equation}\label{eq:thin}
 2(n_t-\rho v_t)\le 2\sigma |E_t|+O(J).
\end{equation}
Here $T$ is fixed. Distances to $\partial E_t$ are horizontal.

\subsection{Planar cell estimates}

Both constructions below retain original sites at distance greater than $50$
from $\partial E_t$ and count cells centered in $E_t$ at distance greater
than $100$ from $\partial E_t$. We complete the projections by auxiliary
sites in the whole plane. In each diagram the centers are uniformly
separated, each center is interior to its own cell and every cell lies
within distance two of its center. Thus the numbers $m_p$ of sides are
bounded and
\[
 \sum_{\text{counted }p}(6-m_p)\ge -O(J).
\]
Indeed, the induced adjacency graph is simple and planar. Edges to
uncounted centers lie in a fixed boundary strip, so there are only $O(J)$
of them by Lemma~\ref{lm:partition}. The same lemma bounds the number
of omitted original sites and the sum of the errors $e_F(6)$ by $O(J)$,
where $F$ is the unit grid square containing the center in question.
We use the fact that a convex $m$-gon containing a disk of radius $r$
has area at least $B(m)r^2$. Move its sides to tangency and apply
convexity of the tangent function to the half-angles between consecutive
outward normals.

\partitle{Direct projection over $E_0$}
For original sites with $y_p\in F$ and $|y_p-y_q|\le5$,
\[
 |z_p-z_q|\le h(y_p)+5e_F(6),\qquad
 |y_p-y_q|\ge\sqrt{1-h(y_p)^2}-C e_F(6).
\]
The vertical difference is at most $0.70$ by the slope bound, so the
projections are $0.70$-separated. Add a maximal family of auxiliary
sites at distance at least one from all original projections and one
another. Ordinary Voronoi cells $V_p$ then have outer radius at most one
and contain disks of radius half the nearest-neighbor distance.
Put $w=\sigma+\rho h$. Since
$(\sigma+\rho h)(1-h^2)\ge\sigma$ for $0\le h\le0.65$, the oscillation
of $w$ on $V_p$ and \eqref{eq:poly} at $s=0$ give
\[
 \int_{V_p}w(y)\dd y\ge\frac{\sigma}{4}B(m_p)-C e_F(6)
 \ge 1+0.0235\sigma(6-m_p)-C e_F(6).
\]
Summing over counted cells gives $n_0\le\int_{E_0}w(y)\dd y+O(J)$,
which is \eqref{eq:thin} for $t=0$.

\partitle{Two power diagrams over $E_1$}
For $p\in X_1$ set
\[
 s_-(p)=z_p-l(y_p),\qquad s_+(p)=u(y_p)-z_p,\qquad
 I_\pm=\left\{p\in X_1:s_\pm(p)<\frac{1}{2}\right\}.
\]
Work separately on each side, suppressing the sign. In coordinates
$(y,s)$, extend the retained shallow sites by a maximal family of
depth-zero sites, each at distance at least one from every other site.
The original sites need not be unit separated in these coordinates.
For $|y_p-y_q|\le5$ their true vertical difference is bounded by both
$|s_p-s_q|+5e_F(6)$ and $0.55$. Thus the projections are $0.8$-separated and
\[
 |y_p-y_q|\ge\sqrt{1-(s_p-s_q)^2}-C e_F(6),
\]
with no error for pairs involving auxiliary sites.

Minimize $|y-y_p|^2+\omega(s_p)$ to obtain the power cells $V_p$.
The covering radius is at most one by maximality. Since
$\max\omega<0.12$, each cell contains its center in its interior and
has outer radius at most two. For $r'=|y_p-y_q|\le5$ the signed distance
to a bisector satisfies
\[
 \frac{1}{2}\left(r'+\frac{\omega(s_q)-\omega(s_p)}{r'}\right)
 \ge\frac{1}{2}r(s_p)-C e_F(6)
\]
by our disk estimate after \cite[Eq.~(4.4)]{LiuA} and Lipschitz continuity
for $r'\ge0.8$. More distant centers cannot affect the cell.
Let $J_\pm$ denote the set of counted centers on each side. For $p\in J_\pm$ put
\[
 a_p=\left(|V_p|-\frac{W(s_p)}{\sigma}-0.0235(6-m_p)\right)_+.
\]
The negative part is at most $C e_F(6)$ by the disk bound and
\eqref{eq:poly}. Summing over the two diagrams and restoring the omitted
sites gives, with $n_{\rm a}$ the number of counted auxiliary sites,
\begin{equation}\label{eq:twoarea}
 \sum_\pm\sum_{p\in I_\pm} W(s_\pm(p))
     +n_{\rm a}+\sigma\sum_\pm\sum_{p\in J_\pm}a_p
 \le 2\sigma |E_1|+O(J).
\end{equation}
Record the surplus and the depths in the measure
\begin{equation}\label{eq:betatwo}
 \beta=\sum_{\rm aux}\delta_{y_p}
       +\sum_\pm\sum_{p\in J_\pm}a_p\delta_{y_p}
       +\sum_\pm\sum_{p\in I_\pm}s_\pm(p)\delta_{y_p},
 \qquad \mathcal B=\beta(1).
\end{equation}
The first sum counts the $n_{\rm a}$ auxiliary sites. Each $a_p$ is
computed on the indicated side.

\subsection{One period in each window}

For a large integer $n$ and $i\in n\Z^2$ put
$g_i(y)=\prod_{r=1}^2(1-\frac{|y_r-i_r|}{n})_+$.
For $i\in E_1$ at distance greater than $30n$ from $\partial E_1$ set
\[
 U_i=\overline{B^2_{10n}(i)},\quad A_i=\min_{U_i}l,\quad
 D_i=\max_{U_i}u,\quad d_i=D_i-A_i,\quad
 \delta_i=\operatorname{osc}_{U_i}l+\operatorname{osc}_{U_i}u.
\]
Lemma~\ref{lm:partition} gives $\sum_i\delta_i=O_{T,n}(J)$.
Keep only windows with $\delta_i\le\zeta$, where $0<\zeta\le0.01$
will be fixed independently of $n$. Call them admissible.
On $U_i$ we have $0.65\le h\le d_i\le T+0.01$ and $d_i-h\le\delta_i$.
The omitted windows and boundary strip affect the partition of unity
on only $O_{T,n,\zeta}(J)$ unit squares in $E_1$. The resulting count
and volume errors have the same order. We suppress $\zeta$ below.

For $X^{(i)}=\{p\in X_1:y_p\in U_i\}$ apply Section~\ref{sec:slab}
between heights $A_i,D_i$ to obtain $Y_i$ of period $2d_i$.
Write $\widetilde s_{i,\pm}$ for the depths relative to these planes,
$P_{i,\pm}$ for the shallow sites and $M_i$ for their intersection.
Then
\begin{equation}\label{eq:depth}
 P_{i,\pm}\subset I_\pm,\qquad
 0\le\widetilde s_{i,\pm}(p)-s_\pm(p)\le\delta_i.
\end{equation}
Put
\[
 \mathcal F_i=\sum_{\nu\in\Fam_{Y_i}\bmod 2d_i}\nu(g_i\circ\pr),\quad
 \mathcal T_i=\Del^{\rm per}_{Y_i}(g_i),\qquad
 \mathcal F=\sum_i\mathcal F_i,\quad \mathcal T=\sum_i\mathcal T_i .
\]
The first sum uses one representative per orbit under vertical period
translations and integrates each signed measure in full.
Testing \eqref{eq:balance} against $g_i$ times a compactly supported
vertical function whose period translates sum to one, and grouping by
orbits, gives
\begin{equation}\label{eq:periodid}
\begin{aligned}
 2\left(\sum_{p\in X^{(i)}}g_i(y_p)-\rho d_i\int_{\R^2}g_i(y)\dd y\right)
   &=\mathcal F_i-\mathcal T_i\\
   &\quad+\sum_\pm\sum_{p\in P_{i,\pm}}g_i(y_p)-\sum_{p\in M_i}g_i(y_p).
\end{aligned}
\end{equation}
Each deep site has two images, each other site just one.

Lemma~\ref{lem:slaballocation} bounds the right side of \eqref{eq:periodid} by
$\mathcal F_i-0.04\mathcal T_i$ plus
\[
 \sum_\pm\sum_{p\in P_{i,\pm}}g_i(y_p)
   \bigl(W(\widetilde s_{i,\pm}(p))-0.02\widetilde s_{i,\pm}(p)\bigr)
 +\frac{C}{n}\sum_\pm\sum_{\substack{p\in P_{i,\pm}\\
                 \dist(y_p,\supp g_i)\le10}}\widetilde s_{i,\pm}(p).
\]
Since $W(s)-0.02s$ is positive and decreasing, \eqref{eq:depth} lets
us use all of $I_\pm$ with actual depths in the first sum.
Replacing the depths in the second sum and $d_i$ by $h$ in the integral
costs $O_{T,n}(\delta_i)$ per window. The enlarged supports have bounded
overlap independently of $n$. Summing and using \eqref{eq:twoarea} gives
\begin{equation}\label{eq:twobudget}
 2(n_1-\rho v_1)\le 2\sigma|E_1|+\mathcal F-0.04\mathcal T
                  -0.02\mathcal B+\frac{C}{n}\mathcal B+O_{T,n}(J),
\end{equation}
where $C$ is independent of $n$.

\subsection{Rigidity and cancellation across periods}

Put $H_2=100(T+a+1)$. Consider $j\in\Z^2\cap E_1$ at distance greater
than $100n$ from $\partial E_1$ such that all windows $|i-j|<3n$ are
admissible. Choose $k=k(j)$ with $g_k(j)\ge\frac{1}{4}$. For $R_2$
to be fixed, set
\[
 B_j=\beta(B^2_{R_2}(j)),\qquad
 T_j=b\sum_{\substack{v\in Y_k\bmod 2d_k\\ \pr v\in B^2_{R_2}(j)}}
                       \kappa_{Y_k}(v),\qquad x_j=(j,A_k).
\]

\begin{lemma}\label{lm:tworigid}
There exist $R_2>10H_2$, $\eta>0$ and $0<\zeta\le0.01$, independent
of $n$, such that if $n\ge100R_2$ and $B_j+T_j<\eta$, then $Y_k$
matches a Barlow packing within $\frac{\varepsilon_0}{4}$ on
$B_{H_2}(x_j)$. No original site projecting into $B^2_{H_2}(j)$
has distance in $[0.4,0.6]$ from either $z=A_k$ or $z=D_k$.
\end{lemma}
\begin{proof}
Otherwise take counterexamples with $R_2\to\infty$, $\eta,\zeta\to0$
and $n\ge100R_2$. Translate $x_j$ to the origin and pass to local
limits of the separated sets with their shallow labels. On fixed disks
the walls converge uniformly to heights $0$ and
$d_\infty\in[0.65,T+0.01]$ along a subsequence. By $B_j\to0$, auxiliary
sites disappear locally and all shallow depths and cell surpluses
tend to zero.

We apply our first-layer argument from \cite[Section~5.1]{LiuB} on each side.
The projections have covering radius at most one. In the limit they lie
on a common plane on each side, so their separation is at least one. The limiting diagram is Voronoi, and cell areas converge
by pointwise convergence off finitely many local bisectors. For each
cell pass to constant degree $m$ along a subsequence. Its limiting
degree $m'$ satisfies $m'\le m$ since each limiting edge persists near
an interior point with exactly two minimizers. The inscribed disk and
$a_p\to0$ give
\[
 \frac{1}{4} B(m')\le |V_\infty|
 \le\frac{1}{\sigma}+0.0235(6-m)\le\frac{1}{4}B(m).
\]
By strict decrease of $B$ and \eqref{eq:poly}, $m'=m=6$ and equality
holds throughout. Each cell is a centered regular hexagon of inradius
$\frac{1}{2}$, so each wall contains a complete unit triangular lattice.

Its covering radius $\frac{1}{\sqrt3}$ forces every site off the layer
to have distance at least $\sqrt{\frac{2}{3}}$ from it. This gives the
height gap and stabilizes the labels in the periodic construction.
The local limit of $Y_k$ therefore contains a complete triangular layer.
Every limiting contact deficit is zero by $T_j\to0$, periodicity and
continuity of the compactly supported weight $f$. By
\cite[Corollary~5.2]{LiuB} this limit is a Barlow packing, a contradiction.
\end{proof}

Group the marks by the half-open squares $C_j=j+[-\frac{1}{2},\frac{1}{2})^2$,
$j\in\Z^2$. Horizontal projection is constant on every vertical orbit, so
\begin{equation}\label{eq:mark}
 \mathcal F=\sum_j\mathcal G_j,\qquad
 \mathcal G_j=\sum_i\sum_{\substack{\nu\in\Fam_{Y_i}\bmod 2d_i\\
                                     \pr c_\nu\in C_j}}
                   \nu(g_i\circ\pr).
\end{equation}
Only $|i-j|<3n$ can contribute. There are $O_T(1)$ terms for each
$j$, by counting marks in one period for each such $i$. Each term
is $O(\frac{1}{n})$ by zero mass, bounded variation and support.
Only $O_{T,n}(J)$ contributing $j$ fail the location or window
conditions above. For the others $g_k\ge\frac{1}{8}$ on $B^2_{R_2}(j)$,
so grouping by $k$ and using bounded overlap in \eqref{eq:balance} gives
\begin{equation}\label{eq:twosum}
 \sum_j(B_j+T_j)\le C_{R_2}(\mathcal B+\mathcal T).
\end{equation}
By \eqref{eq:twosum}, indices with $B_j+T_j\ge\eta$ contribute at most
$\frac{C_{T,R_2,\eta}}{n}(\mathcal B+\mathcal T)$ in absolute value.

Suppose $B_j+T_j<\eta$ and $|i-j|<3n$. Comparing the planes with
$l(j),u(j)$ gives
$|A_i-A_k|+|D_i-D_k|\le2(\delta_i+\delta_k)$.
By Lemma~\ref{lm:tworigid} the two windows use the same image labels
locally. Label an image by $(p,\epsilon,m)$, with $\epsilon=\pm1$
and $m\in\Z$, for the height
\[
 A_i+\epsilon(z_p-A_i)+2m d_i.
\]
On $B_{H_2}(x_j)$ only $|m|\le C_T$ occur. Thus corresponding images
differ vertically by $O_T(\delta_i+\delta_k)$. Decrease $\zeta$ so
this is less than $\frac{\varepsilon_0}{4}$, taking $\varepsilon_0<0.1$.
The configurations then match a common model on $B_{\frac{H_2}{2}}(x_j)$,
with the same pairing by unit separation.

Every orbit in \eqref{eq:mark} for this $j$ has a mark in the first
period above $A_i$, hence a chamber representative by the stability
estimate of Section~\ref{sec:input}. Normalize the vertex labels of
each chamber by subtracting their minimum $m$ from all integer labels.
This selects a unique translate. One vertex then lies within $d_i$
of height $A_i$, so the normalized chamber lies in $B_{\frac{H_2}{4}}(x_j)$
by its diameter bound. Vertex matching therefore pairs these normalized
representatives in both directions. Their marks, the means of their
vertices \cite[Proposition~3.2]{LiuB}, have identical horizontal
projections. In particular they belong to the same $C_j$ even at its
boundary.

By \eqref{eq:stable}, replacing each orbit term by the corresponding
one for $Y_k$ costs $O_T(\delta_i+\delta_k)$. Each fixed orbit then
contributes
\[
 \nu\left(\sum_{|i-j|<3n}g_i\circ\pr\right)=0
\]
because the sum equals one on its support. Each window occurs for
$O(n^2)$ indices $j$ and $\sum_i\delta_i=O_{T,n}(J)$. We conclude that
\begin{equation}\label{eq:twocancel}
 |\mathcal F|\le\frac{C_{T,R_2,\eta}}{n}(\mathcal B+\mathcal T)+O_{T,n}(J).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Fix $L$, $A=100L$ and $T=1000A$ as in Section~\ref{sec:single}, then
$R_2,\eta,\zeta$ as in Lemma~\ref{lm:tworigid} and the orbit comparison.
Choose $n\ge100R_2$ so large that the two coefficients of order
$\frac{1}{n}$ in \eqref{eq:twobudget} and \eqref{eq:twocancel} sum to
less than $0.02$. This proves \eqref{eq:thin} for $t=1$ and makes all
implicit constants absolute.

By Lemma~\ref{lm:partition}, the thick part $Q$ and the two families of
columns are disjoint up to the boundary convention and omit only $O(J)$
sites. Their volumes sum to at most $V(P)$, and
$S(Q)+2|E_0|+2|E_1|\le S(P)+O(J)$. Adding \eqref{eq:single} for
$X\cap Q$ to both instances of \eqref{eq:thin} gives \eqref{eq:D},
with the thick term omitted if $Q$ is empty.

For $P=\conv X$ of dimension three, $1+D\le2V_1(P)$. Hence we may take
$c_0=\max(1,C)$ with $C$ as in \eqref{eq:D}. The reduction in Section~\ref{sec:uniform} covers the
lower-dimensional cases. Monotonicity under $P\subset K$ proves
\eqref{eq:main}. The compactness argument gives no practical numerical
value for $c_0$.
\end{proof}

\appendix
\section{Two special cases in dimension three}\label{app:three}

\subsection{Tilings by tetrahedra and octahedra}

\begin{proposition}\label{app:tiling}
Let $X$ be the unit-separated set of all vertices of a face-to-face
tiling of a convex three-dimensional polytope $K$ by regular tetrahedra
and octahedra of edge length one. Then $R(X)\le 1$, with equality if
and only if $K$ is congruent to $mP_3$ for a positive integer $m$.
\end{proposition}

\begin{proof}
Write $T$ and $O$ for the two tiles. Their interior dihedral angles
are $\alpha=\arccos\frac{1}{3}$ and $\pi-\alpha$. We use
$\frac{\pi}{3}<\alpha<\frac{2\pi}{5}$, which follows by comparing
cosines. Moreover,
$\cos(3\alpha)=-\frac{23}{27}>-\frac{\sqrt3}{2}
=\cos\frac{7\pi}{6}$. Thus $\alpha>\frac{7\pi}{18}$ and
$c_*>1$ by \eqref{eq:opt}.

\partitle{Counting edges}
An interior unit edge meets two tiles of each type. Indeed, three
angles sum to less than $2\pi$, and six sum to more. Five angles
give too little if all are $\alpha$ and too much otherwise. With
four angles only two of each give $2\pi$. A unit edge in the relative
interior of a facet meets one tile of each type. Along an edge of
$K$ the possible types are $T$, $TT$ and $O$, with distinct angles
$\alpha,2\alpha,\pi-\alpha$. The type is therefore constant along
each edge of $K$.

Let $A,B$ count the tetrahedra and octahedra. Let $i,z$ count the
interior and flat boundary unit edges, respectively, and let $t,w,o$
be the total lengths of edges of $K$ of types $T,TT,O$. If $f$ is the
number of boundary triangles, incidence counting gives
\[
 6A=2i+z+t+2w,\qquad 12B=2i+z+o,\qquad 3f=2(z+t+w+o).
\]
There are $2A+4B+\frac{f}{2}$ triangular faces in the tiling.
Euler's formula for the ball gives
\[
 \#X=1+i+z+t+w+o-A-3B-\frac{f}{2}.
\]
Using $\sqrt2\,V(K)=\frac{A}{6}+\frac{2B}{3}$ and
$\frac{S(K)}{\sqrt3}=\frac{f}{4}$, we obtain
\begin{align*}
 \#X-\sqrt2\,V(K)-\frac{S(K)}{\sqrt3}
 &=1+\frac{11t+4w+7o}{36},\\
 2\pi V_1(K)&=(\pi-\alpha)t+(\pi-2\alpha)w+\alpha o .
\end{align*}
Substitution of $c_*$ from \eqref{eq:opt} yields
\begin{equation}\label{app:residual}
 R(X)=1+\frac{c_*-1}{8}(2w-t-3o).
\end{equation}

\partitle{The possible corners}
Intersect the tangent cone at a vertex of $K$ with the unit sphere
centered there. The resulting convex spherical polygon lies in an
open hemisphere. Its perimeter is the sum of the face angles at the
vertex, strictly less than $2\pi$. Its boundary thus consists of
$b=3,4$ or $5$ arcs of length $\frac{\pi}{3}$. The incident tiles
divide the polygon into spherical triangles with angles $\alpha$
and spherical squares with angles $\pi-\alpha$.

At an interior vertex of this subdivision two triangles and two
squares would meet. By spherical excess their combined area is
$2\pi-2\alpha$. The exterior angles of the polygon would therefore
sum to at most $2\alpha$. The possible positive exterior angles are
$\gamma=\pi-2\alpha$, $\alpha$ and $\pi-\alpha$, in increasing order.
Since $4\gamma>2\alpha$ and $2\gamma+\alpha>2\alpha$, there would be
exactly three genuine corners, each of exterior angle $\gamma$.
An equiangular spherical triangle is equilateral. Its sides are
multiples of $\frac{\pi}{3}$ and its perimeter is less than $2\pi$,
so each side would be $\frac{\pi}{3}$. Its interior angles would
then be $\alpha$, contradicting the value $2\alpha$.

There are thus no interior vertices. If the polygon contains $p$
triangles and $q$ squares, triangulating the squares gives
$p+2q=b-2$. In a pentagon triangulated into three triangles the two
diagonals share an endpoint, where the angle would be $3\alpha>\pi$.
The only possibilities are a triangle, two triangles, a square, or a
triangle joined to a square.

\partitle{Balancing the edge lengths}
Only the two-triangle polygon has corners of angle $2\alpha$.
They are opposite, at the endpoints of the common diagonal, and
the other two corners have angle $\alpha$. Thus at each end of a
$TT$ edge the two adjacent facet angles are $\frac{\pi}{3}$ and the
neighboring edges in these facets have type $T$. A facet angle of
$\frac{2\pi}{3}$ occurs only in the triangle-square polygon, where a
straight subdivision vertex separates the arcs leading to a $T$ edge
and an $O$ edge.

Consider a facet with a $TT$ base of length $m$. Its two base angles
are $\frac{\pi}{3}$, leaving a total exterior turn of $\frac{2\pi}{3}$.
The facet is therefore an equilateral triangle or an isosceles
trapezoid with two upper angles of $\frac{2\pi}{3}$. Its legs have
type $T$ and, in the trapezoid case, its top has type $O$. In
particular, there is exactly one $TT$ edge in this facet. If the
legs have lengths $s_1,s_2$ and the top has length $k$ (zero for
a triangle), projection onto the base gives
$m=\frac{s_1+s_2}{2}+k$. Summing over these facets counts each $TT$
edge twice and each other edge at most twice. Hence
\[
 2w\le t+2o,\qquad R(X)\le1-\frac{c_*-1}{8}o\le1
\]
by \eqref{app:residual}.

\partitle{Equality}
If $R(X)=1$, then $o=0$. Only the one-triangle and two-triangle
polygons remain, with angle defects $\pi$ and $\frac{2\pi}{3}$.
Every facet is now equilateral, and adjacent facets have the same
integer side length. If the two kinds of vertices number $j,k$,
the total defect $4\pi$ gives $3j+2k=12$. When $k=0$, we have $w=0$
and \eqref{app:residual} gives $R(X)<1$. When $j=0$, the types $T$ and $TT$
would alternate around each triangular facet, which is impossible.
Thus $j=2$ and $k=3$. The $TT$ edges form a cycle on the latter three
vertices. Each of these vertices also meets both remaining vertices,
which must be the two opposite apices over the equilateral base.
This gives $mP_3$. Conversely, its six lateral edges have type $T$
and its three equatorial edges have type $TT$, so \eqref{app:residual}
gives equality.
\end{proof}

\subsection{Strict local maximality of the bipyramid configurations}

\begin{proposition}\label{app:local}
Let $X_m$ be the configuration in $mP_3$ constructed in
Section~\ref{sec:conjecture}, and let $Y$ be the seven vertices of $P_5$.
For each fixed positive integer $m$, both $X_m$ and $Y$ are strict
local maximizers of $R$ among unit-separated configurations of their
respective cardinalities, modulo rigid motions.
\end{proposition}

\begin{proof}
Put $F(K)=\sqrt2\,V(K)+\frac{1}{\sqrt3}S(K)+c_*V_1(K)$. At fixed
cardinality we must minimize $F$ of the convex hull. A contact is
a pair at distance one. We construct a smooth lower bound for $F$
that agrees with $F$ initially and has positive derivative along
every nonrigid velocity field satisfying $\dot\ell_e\ge0$ at each
contact $e$ of length $\ell_e$.

\partitle{Infinitesimal rigidity}
We first check that a regular tetrahedron, a regular octahedron
and $P_5$ admit only infinitesimal rigid motions if all edge length
derivatives vanish. On the tetrahedron the vertex velocities extend
to an affine field. The symmetric part of its linear term vanishes
as a quadratic form on the six edge vectors, hence identically by
polarization.

The other two polyhedra have poles $\pm h e_3$ and a horizontal
regular $q$-gon of radius $r$, with $q=4$ or $5$. Subtract a
translation and an infinitesimal rotation so that the pole velocities
are $\pm k e_3$. At an equatorial vertex $v_i$, the two lateral edge
constraints force the vertical velocity to vanish and give
\[
 \dot v_i=a v_i+b_i Jv_i,\qquad a=-\frac{hk}{r^2},
\]
where $J$ is rotation through $\frac{\pi}{2}$ in the horizontal plane.
Numbering the vertices counterclockwise, the equatorial edges give
\[
 0=a|v_{i+1}-v_i|^2+
 r^2\sin\Bigl(\frac{2\pi}{q}\Bigr)(b_{i+1}-b_i).
\]
Summing cyclically gives $a=k=0$, and all $b_i$ coincide. The remaining
motion is a rotation about the polar axis.

\partitle{First variations}
For a convex polyhedron with triangular facets the face structure
persists under sufficiently small perturbations of its vertices.
For its exterior angles $\theta_e$ we have
\begin{equation}\label{app:schlafli}
 \sum_e\ell_e\dot\theta_e=0,\qquad
 \dot V_1=\frac{1}{2\pi}\sum_e\theta_e\dot\ell_e .
\end{equation}
Indeed, write $\dot n_f=\omega_f\times n_f$ for each outward unit
face normal. If faces $f,g$ share $e$, then
$u_{fg}=\frac{n_f\times n_g}{\sin\theta_e}$ is its unit tangent
oriented along the boundary of $f$. Differentiating
$n_f\cdot n_g=\cos\theta_e$ yields
$\dot\theta_e=(\omega_g-\omega_f)\cdot u_{fg}$. The first identity,
the Euclidean Schl\"afli formula, follows because the oriented edge
vectors of each face sum to zero. The second follows from the edge
formula for $V_1$. Also, at an equilateral triangle of side $a$ the
partial derivative of area with respect to each side is
$\frac{a}{2\sqrt3}$ by symmetry and homogeneity.

\partitle{The triangular bipyramid}
Slice each half of $mP_3$ at integer values of the four barycentric
coordinates scaled to sum to $m$. Subtracting their integer lower
bounds in each cell leaves a section of $[0,1]^4$ with coordinate
sum $1,2$ or $3$. These sections give regular unit tetrahedra and
octahedra, with vertex set $X_m$. The two subdivisions agree on
the shared face.

For nearby configurations the sum of the volumes of the deformed
cells is a smooth lower bound for the hull volume. Indeed, split
each octahedron into tetrahedra along a fixed diagonal and extend
the vertex displacement affinely on each simplex. Its Lipschitz
constant is less than one for sufficiently small perturbations,
since the mesh is finite and a segment in the original convex body
can be split at simplex boundaries. Adding this displacement to the
identity gives an injective map into the new hull. Its image has
the stated volume, with equality to the hull volume initially.

For either regular cell $Q$ with $e_Q$ edges we have
\[
 \dot V(Q)=\frac{3V(Q)}{e_Q}\sum_{e\ \mathrm{edge\ of}\ Q}\dot\ell_e .
\]
Indeed, the gradients of volume and total edge length at each vertex
are parallel to its radius by the rotations fixing that vertex.
Vertex transitivity gives a common proportionality factor, determined
by dilation. All cell edges are contacts. If their derivatives all
vanish, each cell moves infinitesimally rigidly. These motions agree
across shared triangular faces and hence throughout the mesh.
Thus every nonrigid admissible velocity gives a strictly positive
volume derivative for the mesh.

For $S$ and $V_1$ take the convex hull of just the five original
extreme vertices at their new positions. Monotonicity gives lower
bounds with equality initially. Each long edge is initially a straight
chain of unit contacts, so the derivative of the endpoint distance
is the sum of their length derivatives. Both remaining derivatives
are nonnegative by the area formula and \eqref{app:schlafli}.

\partitle{The pentagonal bipyramid}
The fifteen edge lengths are smooth local coordinates modulo rigid
motions by the rigidity just proved, the inverse function theorem
and $15=3\cdot7-6$. By symmetry the partial derivatives of $F$ are
constant on each of the two edge orbits. It suffices to check the
two variations in which all lengths in one orbit increase at unit
speed and the others stay fixed.

For common equatorial length $e$ and lateral length $s$, use $r_5,a_5$
from Section~\ref{sec:conjecture}. The volume is
\[
 V(e,s)=\frac{5a_5}{3}e^2\sqrt{s^2-r_5^2e^2}.
\]
At $e=s=1$ the $s$ derivative is positive, while
\[
 \frac{\partial V}{\partial e}(1,1)
 =V(1,1)\left(2-\frac{r_5^2}{1-r_5^2}\right)>-V(1,1)
\]
since $r_5^2=\frac{5+\sqrt5}{10}<\frac{3}{4}$.
The ten faces contribute $\frac{5}{3}$ to the $e$ derivative of
$\frac{S}{\sqrt3}$. This exceeds $\sqrt2\,V(1,1)$ since
$a_5<1$ and $h_5<\frac{1}{\sqrt2}$. The surface term increases
also with $s$, and \eqref{app:schlafli} gives positive derivatives
of $V_1$ in both directions. Every individual edge derivative of
$F$ is therefore positive. Rigidity ensures that some edge length
increases to first order for every nonrigid admissible velocity.

\partitle{Passing to a neighborhood}
If strict local maximality failed, there would be noncongruent
feasible configurations approaching the given one with $F$ no larger.
Label their points by proximity and align each configuration by
least squares. The displacement is orthogonal to all infinitesimal
rigid motions of the reference configuration by the first-order
conditions for this alignment. Divide by its norm and pass to a
subsequence converging to a unit velocity field. Each contact has
nonnegative length derivative. Taylor expansion of the smooth lower
bound, which agrees with $F$ at the reference configuration, gives
a nonpositive derivative along this field, a contradiction.
\end{proof}

\section{Small width, lattice packings and Henk's question}\label{app:higher}

Let $K\subset\R^d$ be a nonempty compact convex set and recall that
$R_d(K)=\sum_{j=0}^{d-2}V_j(K)$. The small-width argument uses $d\ge4$.
The projection and lattice estimates hold for every $d\ge2$.

\partitle{A projection estimate}
Write $P_E$ for orthogonal projection onto a $(d-2)$-dimensional
subspace $E$, and $\mathbb B_E$ for its closed unit ball. For $r>0$,
\begin{equation}\label{app:projection}
 \vol_{d-2}(P_E K+r\mathbb B_E)
 \le V_{d-2}(K+r\mathbb B^d)
 \le C_{d,r}R_d(K).
\end{equation}
Here $\vol_0$ of a point is one. To see the first inequality, put
$L=K+r\mathbb B^d$. Integrating over the two-dimensional fibers of
$L$ above $P_E L$, we see from the planar Steiner formula that the
coefficient of $t^2$ in $\vol_d(L+t\mathbb B_{E^\perp})$ is
$\pi\vol_{d-2}(P_E L)$. By monotonicity of mixed volumes
\cite[Chapter~5]{Schneider}, replacing $\mathbb B_{E^\perp}$ by
$\mathbb B^d$ can only increase this coefficient. The new coefficient
is $\pi V_{d-2}(L)$. Expanding $\vol_d(K+(r+t)\mathbb B^d)$ gives
\[
 \pi V_{d-2}(L)=
 \sum_{j=0}^{d-2}\binom{d-j}{2}\kappa_{d-j}r^{d-j-2}V_j(K),
\]
which proves the second inequality.

\subsection{Convex sets of small width}

\begin{proposition}\label{app:width}
For $d\ge4$, bound \eqref{eq:higher} holds if the minimum width of
$K$ is at most $\frac{1}{d}$. For $d=4$ it holds up to width $\frac{1}{2}$.
\end{proposition}

\begin{proof}
Put $n=d-1$. Place $K$ in a strip $0\le z\le h$ of minimum width
$h$, let $P$ be its projection onto $\R^n$ and put $A=|P|$.

\partitle{Counting in the projection}
Let $B\subset P$ be a Boolean combination of at most five convex
subsets of $P$ (counting $P$ itself if used). If $Z\subset B$ has
mutual distances at least $s$, where $\frac12\le s\le1$, then
\begin{equation}\label{app:count}
 \#Z\le \rho_n s^{-n}|B|+O_d(R_d(K)).
\end{equation}
Take a largest $s$-separated set in the flat torus
$\R^n/(L\Z^n)$ with $L>2\diam P+4$. Its number density $\delta$
is at most $\rho_n s^{-n}$ by periodic lifting. The closed
$s$-neighborhood $B^{+s}$ embeds isometrically in this torus.
For any translate of the maximizing set, remove its points in
$B^{+s}$ and insert $Z$. Maximality forces at least $\#Z$ removals.
Averaging over translations gives $\#Z\le\delta|B^{+s}|$.

The difference $B^{+s}\setminus B$ lies in the union of the unit
neighborhoods of the boundaries of the defining convex sets. It
suffices to consider one nonempty such set with closure $F\subset P$.
If $x$ is within distance one of $\partial F$, choose
$q\in\partial F$ with $|x-q|\le1$ and a supporting unit normal $u$
at $q$. Then $x\in T=F+\mathbb B^n$ and
$0\le u\cdot(q+u-x)\le2$. Choose $i$ with $|u_i|\ge1/\sqrt n$.
The supporting plane of $T$ through $q+u$ shows that $x$ lies
within $2\sqrt n$ of an endpoint of its $i$th coordinate chord in $T$.
Put $E_i=e_i^\perp\cap\R^n$. Integrating over these chords bounds
the volume of the unit neighborhood by
\[
 4\sqrt n\sum_{i=1}^n\vol_{d-2}(P_{E_i}T)
 \le 4\sqrt n\sum_{i=1}^n\vol_{d-2}(P_{E_i}K+\mathbb B_{E_i})
 =O_d(R_d(K))
\]
by \eqref{app:projection}. This proves \eqref{app:count}, including
the case of lower-dimensional defining sets.

\partitle{Chord lengths}
If $h=0$, apply \eqref{app:count} to $B=P$ with $s=1$ and use
$V_{d-1}(K)=A$. Otherwise
$K-K$ contains the ball of radius $h$ centered at zero, since its
support function is at least $h$ in every unit direction. Thus some
vertical chord has length $h$. Write the chords as $[l(y),u(y)]$.
The function $\ell=u-l$ is nonnegative and concave. If $\ell(y_0)=h$,
then $\{\ell\ge th\}$ contains $(1-t)P+t y_0$ for $0\le t\le1$.
Integrating the volumes of these sets gives
\begin{equation}\label{app:chord}
 V_d(K)=\int_P\ell(y)\dd y\ge\frac{hA}{d},\qquad V_{d-1}(K)\ge A.
\end{equation}
The second inequality follows by projecting the upper and lower
parts of the boundary separately.

\partitle{Counting by height}
Divide $[0,h]$ into $M$ equal intervals, assigning each endpoint to
one interval. Partition $P$ by the intervals containing $l(y)$ and
$u(y)$. Each part $B$ is a Boolean combination of at most five
convex sets, since $l$ is convex and $u$ is concave. Let $b$ be
the distance from the bottom of the lower interval to the top of
the upper interval. Then $b\le h$ and
$b\le\ell(y)+\frac{2h}{M}$ on $B$. Unit-separated points above $B$
project injectively with separation at least $\sqrt{1-b^2}$.

Suppose $(1-b^2)^{-\frac{n}{2}}\le1+L b$ for $0\le b\le h$.
Applying \eqref{app:count} on each part and summing, we obtain
\begin{align*}
 N_d(K)
 &\le \rho_n A+L\rho_n\left(V_d(K)+\frac{2hA}{M}\right)
        +O_d(R_d(K))\\
 &\le \rho_n V_{d-1}(K)+L\left(1+\frac{2d}{M}\right)\rho_n V_d(K)
        +O_d(R_d(K))
\end{align*}
by \eqref{app:chord}. There are at most $M^2$ parts, and we choose
$M$ in terms of $d$ alone.

For $b\le\frac{1}{d}$, Bernoulli's inequality gives
\[
 (1-b^2)^{-\frac{n}{2}}-1
 \le\frac{nb^2}{2-nb^2}\le\frac{4}{7}b,
\]
since $nb\le1$ and $nb^2\le\frac{1}{4}$. With $M=4d$ the volume
coefficient is at most $\frac{6}{7}\rho_n\le\rho_d$, where the last
inequality follows by taking the product of a packing with $\Z$.

For $d=4$ the function $(1-b^2)^{-\frac{3}{2}}$ is convex on
$[0,\frac{1}{2}]$. Its secant slope between the endpoints is
$2\bigl((\frac{4}{3})^{\frac{3}{2}}-1\bigr)<\frac{11}{10}$.
Take $L=\frac{11}{10}$ and $M=32$. The volume coefficient is at most
$\frac{11}{8}\rho_3=\frac{11\sqrt2}{8}<2\le\rho_4$.
Here $\rho_3=\sqrt2$ by \cite{Kepler,Formal}, and the lattice
$\frac{1}{\sqrt2}\{x\in\Z^4:\sum_i x_i\in 2\Z\}$ has minimum distance
one and covolume $\frac{1}{2}$. This proves \eqref{eq:higher} in
both cases.
\end{proof}

\subsection{A uniform estimate for lattice packings}

\begin{proposition}\label{app:lattice}
For each $d\ge2$ there is a finite constant $C_d$ such that every
translate $\Lambda$ of a unit-separated lattice in $\R^d$ satisfies
\[
 \#(K\cap\Lambda)\le
 \rho_d V_d(K)+\rho_{d-1}V_{d-1}(K)+C_d\sum_{j=0}^{d-2}V_j(K).
\]
The constant is independent of the lattice, its orientation and the
translation.
\end{proposition}

We count along lattice lines in directions chosen according to the
boundary normal. The next lemma controls the cost of varying the
direction. Since a line has no preferred orientation, we measure the
distance between two unit normals by
$\delta(n,m)=\min\{|n-m|,|n+m|\}$.

\begin{lemma}\label{app:normals}
Suppose that $K$ is a full-dimensional polytope. Fix $M>0$ and let
$\omega(x)$ be the maximum of $\delta(n,m)$ over outward unit normals
at pairs of boundary points in the closed ball $\overline B_M(x)$,
taking zero if the ball misses the boundary. For any unit-separated
set $X\subset\R^d$,
\[
 \sum_{x\in X}\omega(x)=O_{d,M}(R_d(K)).
\]
\end{lemma}

\begin{proof}
Choose a maximizing pair for each nonzero summand. Since
$\max\{|n+m|,|n-m|\}\ge\sqrt2$, a fixed finite net of axes contains
a direction $e$ with $|n\cdot e|,|m\cdot e|\ge\frac{1}{2}$.
Group the pairs by axis and by the two signs. In each group use $e$
as the vertical direction and put $p=d-1$. The selected upper
supporting planes have a concave lower envelope $U$ on $\R^p$.
The selected lower planes have a convex upper envelope $L$. Both
graphs are $\sqrt3$-Lipschitz and agree with the corresponding
boundary at the selected contacts. We use only the envelopes present
in the group.

\partitle{Counting the rows}
Identify $e^\perp$ with $\R^p$ and round the projection of each
$x$ in this group to a nearest $k\in\Z^p$. Let $\mathcal K$ be the
set of these indices. Both contact projections are within
$r=M+\sqrt p+1$ of $k$. Each $k$ occurs $O_{d,M}(1)$ times, since
all corresponding $x$ lie within bounded distance of the point over
$k$ on the first contact's Lipschitz graph and are unit separated.

For each coordinate direction $e_i$ count only the rows parallel to
$e_i$ that meet $\mathcal K$. Their indices in the $(d-2)$-plane
$E_i=e^\perp\cap e_i^\perp$ lie within distance $r$ of $P_{E_i}K$.
The unit cubes centered at these indices have disjoint interiors.
They lie in $P_{E_i}K+(r+\sqrt p)\mathbb B_{E_i}$, so by
\eqref{app:projection} the number of rows is
\begin{equation}\label{app:rows}
 \#P_{E_i}\mathcal K\le
 \vol_{d-2}\bigl(P_{E_i}K+(r+\sqrt p)\mathbb B_{E_i}\bigr)
 =O_{d,M}(R_d(K)).
\end{equation}
For $p=1$ there is just one possible row.

\partitle{Slopes on one graph}
As in Lemma~\ref{lm:flat}, choose an integer $a>\sqrt p\,(r+1)$.
For $f=-U$ or $L$, put
\[
 H_f(k)=\sum_{i=1}^p
 \bigl(f(k+ae_i)+f(k-ae_i)-2f(k)\bigr).
\]
Subtract a supporting affine function at $k$ and denote the result by
$g$. Then $g\ge0$, $g(k)=0$ and $H_g(k)=H_f(k)$. For any subgradient
$b$ of $g$ at $y$ with $|y-k|\le r$, choose a coordinate and sign with
$\pm b_i\ge |b|/\sqrt p$. The supporting inequality gives
\[
 H_f(k)\ge g(k\pm ae_i)\ge
 \left(\frac{a}{\sqrt p}-r\right)|b|\ge |b|.
\]
Also $0\le g(k+e_i)\le H_f(k)$ by convexity. Thus every supporting
slope of $f$ at a selected contact projection differs from
$\bigl(f(k+e_i)-f(k)\bigr)_{i=1}^p$ by $O_d(H_f(k))$.

For each $i$ the $i$th summand in $H_f$ is nonnegative. On each
row counted in \eqref{app:rows} we may therefore sum it over the
whole integer interval from the first to the last selected index.
Telescoping leaves at most $2a$ increments of step $a$, giving a
bound of $2a^2\Lip f$ per row. Hence
\[
 \sum_{k\in\mathcal K}H_f(k)=O_{d,M}(R_d(K)).
\]
The map from a slope $s$ to $\frac{(-s,1)}{\sqrt{1+|s|^2}}$ is
Lipschitz. This proves the desired estimate for contacts on the
same graph.

\partitle{Slopes on opposite graphs}
For an upper and a lower contact, reverse the lower normal before
comparison. Put $H=U-L$. Approximating each slope by its forward
differences as above gives
\[
 \delta(n,m)\le C_d\left(H_{-U}(k)+H_L(k)
       +\sum_{i=1}^p |H(k+e_i)-H(k)|\right).
\]
It remains to sum the last term. At both $k$ and $k+e_i$ we have
$|H|\le C_{d,M}$ by the proximity of the two contacts to $x$ and
the slope bounds. Along each coordinate line $H$ is concave.
Clipping its values to $[-C_{d,M},C_{d,M}]$ preserves the selected
differences and gives total variation at most $4C_{d,M}$, since
the sequence first increases and then decreases, with either part
possibly empty. Applying \eqref{app:rows} again bounds the sum of
these absolute differences by $O_{d,M}(R_d(K))$. The multiplicity
bound for $k$ and the finite number of groups complete the proof.
\end{proof}

\begin{lemma}[Weighted column estimate]\label{app:columns}
Let $K$ be a full-dimensional polytope and $\Lambda$ a full-rank
unit-separated lattice of density $\lambda=\frac1{\det\Lambda}$. Fix
$A\ge1$ and at most $A$ primitive vectors $v\in\Lambda$. For each
$v$, take a centered fundamental parallelepiped $C_v$ of the lattice
projected onto $v^\perp$ such that $B_v=C_v+\left[-\frac v2,\frac v2\right]$ has diameter
at most $A$.
Suppose the nonnegative even weights $w_v$ on the unit sphere satisfy
$\Lip w_v\le A$ and
\begin{equation}\label{app:partition}
 \sum_v w_v(n)=1,\qquad
 w_v(n)>0\ \Longrightarrow\ |v\cdot n|\ge c|v|,
 \qquad c=\frac1A.
\end{equation}
Then, with $n$ the outward unit normal,
\begin{equation}\label{app:weighted}
 \#(K\cap\Lambda)\le \lambda V_d(K)
 +\frac{\lambda}{2}\int_{\partial K}\sum_v w_v(n)|v\cdot n|\dd S
 +O_{d,A}(R_d(K)).
\end{equation}
\end{lemma}

\begin{proof}
Since $v$ is primitive, each point of the projected lattice lifts
to a line of sites of spacing $|v|$. Thus $B_v$ tiles by $\Lambda$
up to null sets, and $|C_v||v|=\frac1\lambda$. Put $H=A$ and choose
$M>4\left(H+\left(1+\frac2c\right)H\right)+4H$ in Lemma~\ref{app:normals}.

\partitle{Changing fundamental domains}
Fix one of these domains $B$ and put $E_B(x)=\mathbf1_K(x)-\lambda|(x+B)\cap K|$
at $x\in\Lambda$. For a second domain $B'$ and $a\in\Lambda$ put
\[
 T_a(x)=\lambda\int_{B\cap(B'+a)}
 \bigl(\mathbf1_K(x+z)-\mathbf1_K(x+a-z)\bigr)\dd z .
\]
Central symmetry gives
\[
 T_{-a}(x+a)=-T_a(x),\qquad
 \sum_a T_a(x)=E_{B'}(x)-E_B(x).
\]
For the first identity substitute $z\mapsto-z$. For the second,
the intersections partition $B$ and their images under $z\mapsto a-z$
partition $B'$ up to null sets.

Choose an outward unit normal $n_x$ at a closest boundary point to
$x$. If $T_a(x)\ne0$, then $|a|\le2H$ and the segment between
$x+z$ and $x+a-z$ meets $\partial K$ for some $z$ in the integration
domain. Both endpoints lie within $H$ of $x$ and of $x+a$.
The two chosen boundary points therefore lie in $\overline B_M(x)$.
Evenness and the Lipschitz bound give
$|w_v(n_x)-w_v(n_{x+a})|\le A\omega(x)$.
There are only $O_{d,A}(1)$ possible shifts at each site by separation,
and $|T_a(x)|\le1$. With $B'=B_v$, pair opposite terms and apply
Lemma~\ref{app:normals} to obtain
\begin{align*}
 \sum_x w_v(n_x)\bigl(E_{B_v}(x)-E_B(x)\bigr)
 &=\frac12\sum_{x,a}\bigl(w_v(n_x)-w_v(n_{x+a})\bigr)T_a(x)\\
 &=O_{d,A}(R_d(K)).
\end{align*}
Since $\sum_x E_B(x)=\#(K\cap\Lambda)-\lambda V_d(K)$,
we obtain
\begin{equation}\label{app:transfer}
 \#(K\cap\Lambda)-\lambda V_d(K)
 =\sum_v\sum_{x\in\Lambda}w_v(n_x)E_{B_v}(x)+O_{d,A}(R_d(K)).
\end{equation}

\partitle{Counting the endpoints of a column}
Fix $v$ and put $\ell=|v|$, $e=\frac v\ell$, $C=C_v$, $w=w_v$. Use $e$ as
the vertical direction. For a projected lattice point $y$, the
column with base $y+C$ is tiled by the cells centered on the line
over $y$. Call $x$ good if $\omega(x)<\frac{c}{4}$. The other sites
number $O_{d,A}(R_d(K))$ by Lemma~\ref{app:normals}, so their total
contribution to any sum of bounded cell errors is of this order.

Suppose a good site $x$ has $w(n_x)>0$ and its cell meets the
boundary. Every outward unit normal in $\overline B_M(x)$ then has
absolute $e$-component at least $\frac{c}{2}$ by
\eqref{app:partition}. In particular, the contact projects to the
interior of the projection of $K$, since at the rim there is a
horizontal supporting normal. The upper or lower graph through this
contact extends over the entire base $y+C$ with slopes bounded by
$\frac{2}{c}$. Indeed, follow the graph along each projected segment
from the contact. Before reaching the rim or leaving the ball, the
slope bound keeps the distance to $x$ at most
$H+(1+\frac{2}{c})H$. Our choice of $M$ rules out leaving the ball.
Reaching the rim would give a horizontal supporting normal in the
ball, which is impossible. Thus in
columns whose bases are not contained in the interior of the
projection, only bad sites can contribute nonzero weighted errors.

On every remaining base write the actual chord at $u$ as
$[G(u),F(u)]$. Use the identity
\[
 \mathbf1_K(u,z)=\mathbf1_{\{z\le F(u)\}}+
                  \mathbf1_{\{z\ge G(u)\}}-1 .
\]
The cell error is linear in the indicator and vanishes on constants.
Consider the upper indicator. A nonzero upper error requires the upper graph to meet
the cell. If there is no nonzero weighted upper error at a good
site in the column, only bad sites contribute. Otherwise choose one
such good site $x$. The graph estimate just proved places all
nonzero upper errors of the column in $O_{d,A}(1)$ cells near $x$.
Their nearest boundary points and the upper graph over $y+C$ lie
in $\overline B_M(x)$. By evenness and the Lipschitz bound, at a total cost $O_{d,A}(\omega(x))$ in
this column, we may replace all the weights in the upper sum by
\[
 \overline w_y=\frac{1}{|C|}\int_{y+C}w(n_F(u))\dd u ,
\]
where $n_F$ is the outward upper normal, defined almost everywhere.

Let the heights of the sites on the line be $s+\ell\Z$. For a
constant upper endpoint $F(y)$ the centered intervals of length
$\ell$ give rounding error
$\frac{1}{2}-\bigl\{\frac{F(y)-s}{\ell}\bigr\}$, where braces denote
fractional part. Replacing this constant graph in the volume
integral by the actual graph gives the following unweighted sum
of upper errors in the column.
\[
 \frac{1}{2}-\left\{\frac{F(y)-s}{\ell}\right\}
 +\frac{1}{\ell}\left(F(y)-\frac{1}{|C|}\int_{y+C}F(u)\dd u\right)
 \le\frac{1}{2}+O_{d,A}(\omega(x)).
\]
Indeed, any two upper normals have $e$-components at least
$\frac{c}{2}$, so the norm of their sum is at least $c$. Their
ordinary difference is therefore at most $\omega(x)$, and their
slopes differ by $O_{d,A}(\omega(x))$. Subtracting a supporting affine
function at $y$ gives the stated bound since the linear part
integrates to zero over the centered base. The lower endpoint
satisfies the same estimate upon reversing $e$.

The chosen good sites are counted at most once per endpoint for fixed
$v$. Sum the estimates using Lemma~\ref{app:normals}. Since
$\overline w_y\ge0$, we may extend the projected integrals to the
whole projection. Using $\frac{1}{|C|}=\lambda\ell$ and the projection
factor $|e\cdot n|$ for surface area, we obtain
\[
 \sum_{x\in\Lambda}w_v(n_x)E_{B_v}(x)
 \le\frac{\lambda}{2}\int_{\partial K}w_v(n)|v\cdot n|\dd S
       +O_{d,A}(R_d(K)).
\]
Sum over $v$ and use \eqref{app:transfer} to get \eqref{app:weighted}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{app:lattice}]
Translate both $K$ and $\Lambda$ by $-x_0$ for some $x_0\in\Lambda$,
so that $0\in\Lambda$. If necessary,
extend a lower-rank lattice by orthogonal unit directions. It suffices
to treat full-dimensional polytopes. Indeed, approximate $K$ from
outside by such polytopes and use monotonicity of the count and
continuity of all the intrinsic volumes.

\partitle{A bounded family of lattices}
We can pass to a unit-separated superlattice with determinant at most
$2^d$. If $\det\Lambda>2^d$, some nonzero class modulo $2\Lambda$
contains no vector shorter than two. Otherwise short representatives
of a basis modulo two would be linearly independent and generate a
sublattice of determinant less than $2^d$. Adjoining half a vector
from the indicated class preserves separation and halves the
determinant. This process terminates since
$\det\Lambda\ge\frac{\kappa_d}{2^d}$ by disjointness of the balls
of radius $\frac{1}{2}$.

These lattices admit basis matrices in a compact set. To see this,
choose a shortest nonzero vector $v$. It is primitive, and $|v|$
is bounded above because the open ball of radius $\frac{|v|}{2}$
injects into the quotient torus. The orthogonal projection
onto $v^\perp$ is a lattice of covolume $\frac{\det\Lambda}{|v|}$
and minimum length at least $\frac{\sqrt3}{2}|v|$. Indeed, a nonzero
projected vector lifts to a vector with axial component of magnitude
at most $\frac{|v|}{2}$. Induction on dimension, with rescaling of
the lower bound for the minimum length, gives a bounded projected
basis. Lift it in the same way and adjoin $v$. The resulting bases
are bounded, and the determinant and minimum length bounds persist
under limits.

\Needspace{9\baselineskip}
\partitle{Directions and weights}
Put $\lambda=\frac{1}{\det\Lambda}$. We seek finitely many primitive
vectors $v\in\Lambda$ and nonnegative even Lipschitz weights $w_v$
on the sphere satisfying
\begin{equation}\label{app:weights}
 \begin{gathered}
  \sum_v w_v(n)=1,\qquad
  \lambda\sum_v w_v(n)|v\cdot n|\le\rho_{d-1},\\
  w_v(n)>0\quad\Longrightarrow\quad |v\cdot n|\ge c|v|.
 \end{gathered}
\end{equation}
We require $c>0$ with $\frac{1}{c}$, the number and lengths of the
vectors and the Lipschitz constants bounded in terms of $d$ alone.

Fix a lattice and a normal $n$. If the subgroup $n\cdot\Lambda$
is dense, take a vector with $0<\lambda v\cdot n<\rho_{d-1}$ and
divide out any common integer factor. Both strict inequalities
persist for nearby normals and basis matrices. Otherwise
$n\cdot\Lambda=g\Z$ for some $g>0$. The layer $v\cdot n=g$ has
number density $\lambda g\le\rho_{d-1}$, since the parallel layers
are spaced by $g$ and each is unit separated. All its vectors are
primitive. Choose finitely many whose convex hull contains $gn$
in its interior relative to the layer. This is possible because
the layer is a translate of a full lattice in its hyperplane.

Under a small linear deformation, the orthogonal projection of zero
onto the deformed layer remains in the deformed convex hull. Use its
convex coefficients as weights. For nearby normals the scalar products
remain positive and their weighted mean is at most the distance to the
layer. For every unit-separated deformation, the same layer argument
therefore gives the bound $\rho_{d-1}$ in \eqref{app:weights}. Shrinking
the neighborhood bounds the normalized scalar products away from zero.

Use each choice also near the opposite normal. For each fixed basis,
take a finite cover of the sphere by such antipodally symmetric pairs
of patches. The local choices work on a common neighborhood of this
basis. Normalize the distances to the complements of the paired
patches by their sum. This gives an even Lipschitz partition of unity.
For each deformed basis the local convex coefficients are independent
of the normal, so combining the choices gives \eqref{app:weights}
with uniform Lipschitz bounds. A finite cover of the compact family
of bases makes all the bounds uniform.

\partitle{Applying the column estimate}
Extend each $v$ to a lattice basis and project the remaining basis
vectors onto $v^\perp$ to obtain $C_v$ as in Lemma~\ref{app:columns}.
In each of the finitely many basis neighborhoods we can use the
same integer basis extensions throughout. Hence $\diam B_v$ is
bounded in terms of $d$ alone. Increasing $A$ if necessary, we meet
all the hypotheses of Lemma~\ref{app:columns} with $A$ depending
only on $d$. By \eqref{app:weights} the integral term in
\eqref{app:weighted}, including its prefactor, is at most
\[
 \frac{\rho_{d-1}}2 S_d(K)=\rho_{d-1}V_{d-1}(K).
\]
Finally $\lambda\le\rho_d$ by unit separation. This proves the
proposition, since passage to a superlattice can only increase the
count.
\end{proof}

\Needspace{28\baselineskip}
\subsection{Henk's question on the first two coefficients}\label{app:henksection}

In 2004 Henk \cite[p.~2089]{Henk2004} asked whether the coefficients
of $V_d$ and $V_{d-1}$ in Wills' conjecture can both be retained if
one allows a dimension-dependent factor on the remaining intrinsic
volumes. We answer this question by applying Lemma~\ref{app:columns}
directly to the standard lattice.

\begin{corollary}\label{app:henk}
For every integer $d\ge2$ there is a constant $C_d<\infty$ such that
every nonempty compact convex set $K\subset\R^d$ satisfies
\begin{equation}\label{app:henkeq}
 \#(K\cap\Z^d)\le V_d(K)+V_{d-1}(K)
                       +C_d\sum_{j=0}^{d-2}V_j(K).
\end{equation}
\end{corollary}

\begin{proof}
First let $K$ be a full-dimensional polytope. For $\Lambda=\Z^d$
the density is $\lambda=1$. Take the coordinate vectors $e_i$ as
the primitive directions and use the same centered unit cube
$\left[-\frac12,\frac12\right]^d$ for every $B_{e_i}$. Put $\tau=\frac1{2\sqrt d}$ and
\[
 w_{e_i}(n)=
 \frac{(|n_i|-\tau)_+}{\sum_{j=1}^d(|n_j|-\tau)_+},
 \qquad n=(n_1,\ldots,n_d)\in S^{d-1}.
\]
Since $\max_i|n_i|\ge\frac1{\sqrt d}$, the denominator is at least $\tau$.
These weights are even and Lipschitz with constants depending only
on $d$. They sum to one, and $w_{e_i}(n)>0$ implies $|n_i|>\tau$.
Thus Lemma~\ref{app:columns} applies with $A$ depending only on $d$.
As $\sum_i w_{e_i}(n)|n_i|\le1$, we obtain
\[
 \#(K\cap\Z^d)-V_d(K)
 \le \frac12\int_{\partial K}\sum_{i=1}^d w_{e_i}(n)|n_i|\dd S
       +O_d(R_d(K))
 \le V_{d-1}(K)+O_d(R_d(K)).
\]
For an arbitrary $K$, take full-dimensional polytopes $K_m\supset K$
converging to $K$ in the Hausdorff metric. Then
$\#(K\cap\Z^d)\le\#(K_m\cap\Z^d)$ for every $m$, and the right side
of \eqref{app:henkeq} for $K_m$ converges to that for $K$ by continuity
of intrinsic volumes.
\end{proof}

In dimension one, counting in an interval gives
$\#(K\cap\Z)\le V_1(K)+V_0(K)$.

Both leading coefficients in \eqref{app:henkeq} are necessary.
For a positive integer $m$, the cube $[0,m]^d$ contains $(m+1)^d$
lattice points and has $V_j([0,m]^d)=\binom dj m^j$. Comparing the two highest powers of $m$ forces
the volume coefficient to be at least one and, with this coefficient
fixed at one, the coefficient of $V_{d-1}$ to be at least one.

\section*{Declaration of Generative AI Use}
The author formulated Conjecture~2 and proposed the general form of
Conjecture~1. GPT-6.3 Astra identified the candidate optimal constants
$c_*$ and $C_*$ in Conjecture~1 and proved a weaker intermediate
result, stated as Theorem~1.

At the author's request, GPT-6.3 Astra investigated special cases of
both conjectures, obtaining the results presented in Appendices~A
and~B. In the course of this investigation, GPT-6.3 Astra independently
recognized that the method developed in Appendix~B could also be used
to resolve Henk's 2004 question~\cite{Henk2004}. The resulting
affirmative answer is presented in Appendix~B.3. The author has yet to gain a full understanding of the methods and proofs presented in this paper, particularly those in Appendices~A and~B.

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\end{document}